\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath}
\usepackage{amssymb,amsthm,xcolor,hyperref}
\definecolor{ink}{RGB}{16,65,78}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={Yaozhi Tang},pdftitle={Phase Convergence and Drift at a Period-21 Threshold of the Heavy-Ball Method}}
\newcommand{\R}{\mathbb R}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\mc}{m_{\rm c}}

\newcommand{\E}{\mathcal E}
\newcommand{\B}{\mathcal B}

\newcommand{\J}{\mathcal J}
\newcommand{\I}{\mathrm i}
\newcommand{\cl}{\mathcal F}
\newcommand{\lag}{\mathcal L}

\newcommand{\dt}{\Delta}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\begin{document}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Phase Convergence and Drift at a Period-21\\[4pt]
Threshold of the Heavy-Ball Method}\\[11pt]
{\large Yaozhi Tang}\\[3pt]
{\small 28 December 2026}
\end{center}
\begin{abstract}
Can a heavy-ball trajectory accumulate on a continuum of cycles
without approaching any one of them? On an explicit patch of a
three-frequency threshold for strongly convex objectives with
Lipschitz gradient, the least dimension permitting such drift is eight.
Every trajectory is bounded and has square-summable 21-step
displacements. Through dimension seven it converges phase by phase
to a single periodic solution. In dimension eight each phase
can have a nondegenerate arc of limit points even when only the
position is observed.
For $d\ge8$, every nonempty compact connected subset of
$\R^{\lfloor3(d-6)/4\rfloor}$ can occur, up to homeomorphism, as the
cluster set of each phase of one trajectory. The update permutes
21 disjoint copies cyclically. A finite-window energy and the rigidity
of neighboring cycles give the dimension obstruction. Interpolation
along an infinite trajectory gives the converse. If the gradient is
everywhere differentiable, each trajectory converges geometrically
to the minimizer, although a single real analytic objective in
dimension six need not admit a uniform relative geometric estimate.
The principal results have Lean proofs for the normalized dynamics.
\end{abstract}

\section{The phase convergence question}
If the distance between successive visits to a given phase of
an iteration tends to zero, must those visits converge? The question
arises for Polyak's heavy-ball method \cite{Polyak} at a threshold
where nonconstant periodic solutions first become possible as the
strong convexity bound decreases. On the patch studied here such
solutions have least period 21 and require six position coordinates.
With a seventh coordinate each phase still settles to a single point.
With eight, a trajectory can visit neighborhoods of infinitely many
different cycles at arbitrarily late times, even while the squared
distances between successive visits to each phase are summable.

\subsection{Dynamics and parameters}
Let $\cl_m$ consist of differentiable $m$-strongly convex functions with
$1$-Lipschitz gradient on a finite-dimensional Euclidean space. Bounds
need not be optimal. With two arbitrary initial positions $x_0,x_1$, put
\begin{equation}\label{hb}
 x_{t+1}=(1+b)x_t-bx_{t-1}-G\nabla f(x_t),\qquad t\ge1 .
\end{equation}
This normalization divides the original objective by $L$ and sets
$G=\alpha L$, $b=\beta$, $m=\mu/L$. Translate the minimizer to zero and
subtract the minimum. Write $Z_t=(x_t,x_{t+1})$, $S_t=\norm{Z_t}^2$.
Use the Euclidean norm on positions and
$\norm{(x,y)}=\max(\norm{x},\norm{y})$ on states. The state update is
\[
 T_f(x,y)=\big(y,(1+b)y-bx-G\nabla f(y)\big).
\]
Write $\Omega$ for the cluster set of $(Z_n)$ and
\[
 \Omega_i=\bigcap_{N\ge0}\overline{\{Z_{21n+i}:n\ge N\}},
 \qquad 0\le i<21.
\]
We say that a trajectory \emph{converges phase by phase} if all 21
subsequences converge. We call failure of this property \emph{drift}
when the trajectory is bounded and $Z_{n+21}-Z_n\to0$.
Throughout, $d$ denotes the dimension of $x$, so states lie in $\R^{2d}$.

Use the exact constants
\[
 G_*=\frac{89631}{40000},\qquad b_*=\frac{769}{1250},\qquad
 \mc=0.009362812665754.
\]
Let $\B$ be the closed square of radius $10^{-6}$ in the maximum norm
about $(G_*,b_*)$ and $\E=\B\times[\mc-5\cdot10^{-6},\mc+5\cdot10^{-6}]$.
The decimal $\mc$ is the center of an isolating interval.
The exact critical parameter at the center of $\B$ is slightly
smaller, as the strict bounds in Section~\ref{certificate} show.
To define the critical value precisely we use the following three rows.
For $\theta\in\mathbb R$ let $x=\cos\theta$, $D=G(1-m)$, and write
\[
 H=1+b-be^{-\I\theta}-e^{\I\theta},\qquad
 M=(H-Gm)/D,\qquad
 \phi_\ell=\Re\big[\overline M(1-M)(e^{-\I\ell\theta}-1)\big].
\]
In the following calculations $m<1$. For nonzero integers $\ell$ define
$P_\ell(x)=D^2\phi_\ell/(1-x)$ by polynomial continuation at 1. If
$n=|\ell|$, $a=(1+b)(1-x)-Gm$, $q=1-b$, and $T_n,U_n$ are the
Chebyshev polynomials of the first and second kinds, then
\begin{equation}\label{poly}
 P_\ell=(a^2-Da+q^2(1-x^2))\,\frac{1-T_n(x)}{1-x}
       +Dq\,\mathrm{sgn}(\ell)(1+x)U_{n-1}(x).
\end{equation}
Put $\J=\{3,4,5\}$, $\theta_j=2\pi j/21$, $x_j=\cos\theta_j$,
and $p_\ell=(P_\ell(x_j))_{j\in\J}$ in increasing column order.
Define
\begin{equation}\label{det}
 \dt=\det\begin{pmatrix}p_1\\p_9\\p_{-4}\end{pmatrix},
 \qquad w=p_9\times p_1,\qquad W=\sum_j w_j .
\end{equation}
For each $(G,b)\in\B$ let $m=\tau(G,b)$ be the unique root of
$\dt=0$ in the indicated interval. Lemma~\ref{finite} and the sign
test that follows it justify this definition. We refer to this graph
over $\B$ as the critical patch.

\subsection{Main results}
\begin{thm}[Sharp dimension for drift]\label{main}
Fix any tuning on the critical patch. In every finite dimension, for
every $f\in\cl_m$ and every initial pair, the states are bounded,
\[
 \sum_{n\ge0}\norm{Z_{n+21}-Z_n}^2<\infty,
 \qquad \Omega\subseteq\{Z:T_f^{21}Z=Z\}.
\]
If $d\le7$, the trajectory converges phase by phase to one periodic
solution, possibly the fixed point. In dimension eight one objective
and one initial pair give nondegenerate arcs as the cluster sets
of both $(Z_{21n+i})_{n\ge0}$ and $(x_{21n+i})_{n\ge0}$ at every phase.
Thus the least dimension admitting drift is eight.
\end{thm}

\begin{thm}[Prescribed limit dynamics]\label{realize}
For each tuning on the critical patch, each $d\ge8$, and each nonempty
compact connected metric space $K$ admitting a continuous injection
into $\R^{\lfloor3(d-6)/4\rfloor}$, there exist one
$f\in\cl_m$, an initial pair and a homeomorphism
\[
 \Phi: K\times\mathbb Z/21\mathbb Z\longrightarrow\Omega,\qquad
 T_f\Phi(u,i)=\Phi(u,i+1),\quad
 \Phi(K\times\{i\})=\Omega_i .
\]
Every state in $\Omega$ has least period 21. Moreover, writing
$\Phi(u,i)=(\mathcal X_i(u),\mathcal X_{i+1}(u))$, the map $(u,i)\mapsto \mathcal X_i(u)$
is injective. Each $\mathcal X_i$ is a homeomorphism onto the cluster set
of $(x_{21n+i})_{n\ge0}$. When $K$ has more than one point, none
of these position subsequences converges.
\end{thm}

A continuous injection of $K$ into the coordinate space identifies it
homeomorphically with its image by compactness. The objective and initial
pair may depend on the tuning and on $K$. The following table concerns
the critical graph. The last column lists examples up to homeomorphism
that occur in all 21 phases of the same trajectory.
\begin{center}
\small
\begin{tabular}{lll}
\hline
$d$ & Universal behavior & Possible phase cluster set\\
\hline
$1$--$5$ & Geometric convergence to zero & Only the minimizing state\\
$6$--$7$ & Convergence phase by phase & A point on a nonconstant cycle\\
$8$ & Vanishing 21-step displacement & A nondegenerate arc\\
$9$ & Vanishing 21-step displacement & A closed disk\\
$10$ & Vanishing 21-step displacement & A closed 3-ball\\
\hline
\end{tabular}
\end{center}

\lead{The two sides of the threshold.}
For $(G,b,m)\in\E$ with $m>\tau(G,b)$, in every fixed finite
dimension there are $C>0$ and $0<r<1$ such that
\begin{equation}\label{relrate}
 \norm{T_f^n Z}\le C r^n\norm{Z}
 \qquad(f\in\cl_m,\ Z\in\R^{2d},\ n\ge0).
\end{equation}
At equality the same assertion holds for $d\le5$. The constants in
both statements may depend on the tuning and dimension.
For $0<m\le\tau(G,b)$ and $d\ge6$, one can realize a cycle of
least period 21. These claims follow in
Sections~\ref{construct}--\ref{low}. Theorem~\ref{smoothth}
addresses the dependence of the rate on the initial state when the
objective has additional smoothness.
\lead{Prior work.}
Goujaud, Taylor and Dieuleveut \cite{GTD} study cycling as an
obstruction to acceleration. Pasechnyuk-Vilensky and Tak\'a\v{c}
\cite[Theorems 3.16--3.17]{PV} identify the mixed spectrum at the
central period-21 threshold. Their subsequent treatment
\cite[Theorems 4.1 and 4.3, Proposition 4.4]{PV2} characterizes
minimal rotations, realizes every irrational angle on one objective
on the cycling side, and restricts the possible irrational angles
at the threshold. The system in Theorem~\ref{realize} for nonsingleton
$K$ is not minimal. Each of its points has a finite orbit and the
accumulation set of a single external orbit contains all those orbits.
A different critical family in Ma's archive \cite{Ma} has a rate
strictly below one in every fixed finite dimension. The patch here
already supports nonconstant cycles in dimension six.
Ren and Zheng \cite[Theorem 1.2 and Section 5.2]{RZ} establish
rigidity of individual cycles at the central tuning and give the
six lags used below. We verify uniform estimates on a patch of the
threshold and compare distinct cycles of the same objective at a
common energy. This comparison rules out drift through dimension
seven even though nonconstant cycles are possible in dimension six.

Fokin \cite[Theorem 2]{Fokin} gives a realization result for
stationary limit sets of continuous-time gradient systems under a
complementary-domain boundary condition. For example, a compact
connected subset of a hyperplane in $\R^{p+1}$ with $p\ge1$
is the boundary of its connected complement. One can cross the
hyperplane outside a ball containing the set. For continuous maps
with a totally periodic limit set, Marzougui and Naghmouchi
\cite[Theorem 1.2 and Corollary 1.3]{MN} describe its finitely many
cyclically permuted components. The cyclic product in
Theorem~\ref{realize} has an abstract realization by
Akin and Rautio \cite[Theorem 3.13(a)]{AR}. The shift on
$K\times\mathbb Z/21\mathbb Z$ is chain transitive. At any prescribed
accuracy, connectedness gives a finite chain in $K$ between two
specified points, and repeating the last point adjusts the length
modulo 21. Their theorem realizes the shift on the limit set of an
external orbit in a larger compact metric space.

Here the dynamics must follow the heavy-ball recurrence with fixed
coefficients and one strongly convex objective in a specified
Euclidean dimension. For nonsingleton $K$ every orbit in $\Omega$
is finite, while one orbit outside it accumulates on all of $\Omega$.
To construct the latter, we verify the convex interpolation
inequalities of \cite{THG,AM} for every ordered pair of times in a
common infinite tail.

\lead{Relation to the companion manuscript.}
The companion manuscript \emph{Two robust dimension gaps for the
heavy-ball method} gives open regions separating convergence to a
minimizer from the existence of cycles. The distinction here occurs
on the critical graph itself. A nonconstant exact cycle of length
21 has constant phase subsequences and consequently does not drift.
The two proof packages share 30 auxiliary modules used in the
calculation at period 21, including their dependencies. Both
packages build independently. No dimension-gap theorem from that
manuscript enters the proof here.

\lead{Proof outline.}
Sections~\ref{certificate}--\ref{low} derive the energy and the shape
of each periodic orbit. Section~\ref{nodrift} proves finiteness on
positive energy levels, and Section~\ref{drift} constructs an
example of drift, proving Theorem~\ref{main}. Section~\ref{frame}
proves Theorem~\ref{realize} and bounds dimensions of immersed families.
Section~\ref{smooth} studies additional regularity. Appendix~\ref{audit}
specifies the finite checks.

\section{The three-contact certificate}\label{certificate}
\begin{lem}[Finite certificate]\label{finite}
Throughout $\E$, $w_j>0$, $W<2$, and $p_\ell w<0$ for every
nonzero residue other than $1,9,-4$ modulo 21, with vectors paired
by the dot product. One has
\[
 13<\dt_G<14,\qquad 37<\dt_b<38,\qquad -14<\dt_m<-13 .
\]
For $\lag=(1,9,-4,-25,-12,21)$ there exist positive multipliers
$\lambda_\ell$, $\lambda_1=1$, and a height $h_0$ such that
\begin{equation}\label{polyid}
 \sum_{\ell\in\lag}\lambda_\ell P_\ell(x)
 =h_0+R(x)\prod_{j\in\J}(x-x_j)^2,\qquad
 h_0=-\frac{\lambda_{-4}+\lambda_{-25}}{W}\dt .
\end{equation}
Here $R>3/10$ on $[-1,1]$ and the positive coefficient of $-\dt$
is greater than $7/100$.
\end{lem}

\begin{proof}
Ren and Zheng \cite[Section 5.2]{RZ} use this lag set at the
central tuning. Throughout $\E$ we set $\lambda_1=1$ and solve the
six equations prescribing the same value $h_0$ and zero derivative
at the three nodes. The unknowns are five multipliers and
$h_0$. Section~\ref{audit} describes the rational enclosure of all
pivots, multipliers and quotient coefficients. The exact equations
imply divisibility after subtracting the common height.
The multipliers can be chosen continuously on $\E$ since the system
has a nonsingular coefficient matrix throughout. At the nodes,
lags in the same residue class are identical and the class of 0
vanishes. Taking the dot product with $w$ gives the formula for
$h_0$ since $p_{-4}w=-\dt$. The remaining bounds follow by interval
arithmetic. In particular the derivative estimates hold on the
faces as well as in the interior by applying the product rule to
the polynomial expression for $\dt$.
\end{proof}

The minimum of $\dt$ on the lower face in $m$ exceeds
$1.5\cdot10^{-5}$ and its maximum on the upper face is below
$-1.5\cdot10^{-5}$. Monotonicity reduces these tests to two corners.
The intermediate value theorem and strict decrease in $m$ give a
unique root in the interior of each vertical interval. In particular
$\dt>0$ below the graph and $\dt<0$ above it. The real analytic map
\[
 (G,b,m)\longmapsto (G,b,\dt(G,b,m))
\]
has invertible derivative at each point of the graph. Apply its
local inverse to $(G',b',0)$ near that point. Its last coordinate
stays in the isolating interval and hence agrees with $\tau(G',b')$
on the square. This gives an analytic continuation near each
boundary point as well. Implicit differentiation gives
$\tau_i=-\dt_i/\dt_m$ for $i=G,b$ on these branches, so $\tau$
increases strictly in both variables. The center satisfies
\[
 0.009362812665753898<\tau(G_*,b_*)<0.009362812665753899 .
\]

\section{Interpolation and cycle construction}\label{construct}
For $f\in\cl_m$ set
\[
 h(x)=\frac{f(x)-m\norm{x}^2/2}{1-m},\quad
 u(x)=\nabla h(x),\quad v(x)=x-u(x),
\]
\[
 \pi(x)=\ip{x}{u(x)}-h(x)-\tfrac12\norm{u(x)}^2 .
\]
The two quadratic bounds on $f$ give convexity and the upper quadratic
bound with constant one for $h$. In particular
\begin{align}
 D_{ij}&=\pi_j-\pi_i+\ip{v_i}{u_i-u_j}\nonumber\\
 &=h_i-h_j-\ip{u_j}{x_i-x_j}-\tfrac12\norm{u_i-u_j}^2\ge0 .\label{gaps}
\end{align}
Indeed $h-\ip{u_j}{\cdot}$ is minimized at $x_j$ and its upper bound
at $x_i$ gives the decrease $\norm{u_i-u_j}^2/2$ at $x_i-u_i+u_j$.
Adding the two directions gives $\norm{u_i-u_j}\le\norm{x_i-x_j}$.
The two gaps with the origin give $0\le\pi_i\le\ip{u_i}{v_i}$.
These are the smooth convex interpolation inequalities \cite{THG}.

\lead{Orthogonal planes.}
For $\dt\ge0$ in $\E$, take
\[
 X_i=\bigoplus_{j\in\J}\sqrt{\frac{w_j}{1-x_j}}\,
 (\cos(i\theta_j),\sin(i\theta_j)),\qquad
 H_i=(1+b)X_i-bX_{i-1}-X_{i+1}.
\]
Put $a_i=(H_i-Gm X_i)/D$, $v_i=X_i-a_i$. The support inequalities are
\begin{equation}\label{support}
 D^2\ip{v_i}{a_i-a_{i+\ell}}=-p_\ell w\ge0 .
\end{equation}
The modes have zero mean. Averaging over lags and using strict
inequalities for inactive residues gives $d_0=\ip{v_i}{a_i}>0$,
independent of $i$. All the positions are distinct since mode 4 has
order 21. The same holds for $v_i$ since $G-H$ is nonzero at this mode.

\lead{One objective for all integer dilates.}
We recall the interpolation argument for a possibly infinite set of
samples $(u_i,v_i,\pi_i)$ satisfying \eqref{gaps} and the bounds
against the origin, where $x_i=u_i+v_i$. Define
\[
 P(y)=\sup\big(\{0\}\cup
       \{\pi_i+\ip{v_i}{y-u_i}:i\}\big),\qquad
 h(x)=\sup_y\{\ip{x}{y}-\tfrac12\norm{y}^2-P(y)\}.
\]
Here $P$ is lower semicontinuous and convex with $P(0)=0$. It may
take the value $+\infty$ away from the samples. The gap inequalities
give $P(u_i)=\pi_i$ and $v_i\in\partial P(u_i)$. The second supremum
has a unique maximizer $u(x)$ by coercivity and strict convexity of
the negated objective on its effective domain. It satisfies
$x-u(x)\in\partial P(u(x))$. Monotonicity of the subgradient gives
a 1-Lipschitz map $u$. Evaluating the formula for $h$ at the
maximizers for $x$ and $x'$ gives
\[
 \ip{u(x)}{x'-x}\le h(x')-h(x)\le\ip{u(x')}{x'-x} .
\]
Hence $\nabla h=u$. In particular $u(x_i)=u_i$, and
$f(x)=m\norm{x}^2/2+(1-m)h(x)$ belongs to $\cl_m$ with minimum
zero at the origin.

At $m=\tau$ apply this construction to the samples
\[
  (u_{ki},v_{ki},\pi_{ki})=(k a_i,k v_i,k^2d_0/2),
       \qquad k=0,1,2,\ldots,\quad 0\le i<21 .
\]
The bounds against the origin hold since
$\ip{u_{ki}}{v_{ki}}=k^2d_0$. The gap from $(k,i)$ to $(l,j)$ is
\[
 \tfrac12d_0(k-l)^2+kl\ip{v_i}{a_i-a_j}\ge0 .
\]
Consequently the same objective realizes the heavy-ball recursion
on every nonnegative integer dilation of the cycle. All positive dilations have
least period 21. The same samples embed isometrically in any $d\ge6$,
and the interpolation argument applies there unchanged. Finally,
decreasing the required strong convexity modulus preserves the
admissibility of this objective. This proves the existence assertion
for the whole vertical interval $0<m\le\tau$.
\lead{The quadratic case.}
For a Hessian eigenvalue $s\in[m,1]$ the characteristic polynomial is
\begin{equation}\label{schur}
 z^2-(1+b-Gs)z+b.
\end{equation}
Its roots lie in the open unit disk since $0<b<1$ and
$0<Gs<2(1+b)$. Indeed a nonreal pair has modulus $\sqrt b$, while
for real roots the product and the signs at $1,-1$ suffice.
\section{From a circle inequality to all trajectories}\label{energy}
Work on the compact part of $\E$ where $m\ge\tau$.
The recurrence can be run backwards since $b>0$. For any finite
range of integer offsets, all corresponding positions are Lipschitz
functions of the current pair with a uniform constant, by forward
and backward substitution. We use negative indices only to define
finite windows. Along a trajectory, $u_t$ is the linear filter with
symbol $M$, since $D u_t=(1+b-Gm)x_t-bx_{t-1}-x_{t+1}$.

\subsection{A finite-window identity}
Let $r_t=\sum_\ell\lambda_\ell\ip{v_t}{u_{t+\ell}-u_t}$.
For a real quadratic expression in inner products of shifts, its
circle symbol is its value on the planar unit wave $x_t=e^{\I t\theta}$
with the real Euclidean inner product. The symbol of $r_t$ is
\[
 \Psi(\theta)=\sum_\ell\lambda_\ell\phi_\ell
  =\frac{1-x}{D^2}\left(h_0+R(x)\prod_{j\in\J}(x-x_j)^2\right) .
\]
For $z=e^{\I\theta}$ it satisfies
\begin{equation}\label{circle}
 \Psi(\theta)\ge\kappa |z^{21}-1|^2+
                \frac{h_0}{2D^2}|z-1|^2,\qquad \kappa=2^{-40}.
\end{equation}
Indeed $|z^{21}-1|^2=2^{21}(1-x)\prod_{j=1}^{10}(x-x_j)^2$,
the seven omitted squared distances are at most 4 each, $R>3/10$
and $D^2<6$.

\lead{A common finite list of squares.}
Set
\[
 A=(1-x)\prod_{j\in\J}(x-x_j)^2,\qquad
 P=\prod_{j\in\{1,\ldots,10\}\setminus\J}(x-x_j)^2 .
\]
Writing $s=\kappa 2^{21}D^2$, the identity behind \eqref{circle} is
\[
 \Psi-\kappa |z^{21}-1|^2
   =\frac{h_0}{D^2}(1-x)+\frac{A}{D^2}
      \left((R-\tfrac15)+(\tfrac15-s4^7)+s(4^7-P)\right).
\]
Here $1/5-s4^7>0$ since $6\kappa 2^{21}4^7=3/16$.
By the degree-50 Bernstein test in Section~\ref{audit},
$R-1/5$ is a nonnegative combination of
$e_i(x)=((1+x)/2)^i((1-x)/2)^{50-i}$ for $0\le i\le50$.
Thus the residual on the left is a nonnegative combination of 54
fixed functions
\[
  1-x,\quad A,\quad A(4^7-P),\quad A e_i\quad(0\le i\le50).
\]
All 54 are strictly positive at $\theta=2\pi/21$, where $P=0$.
The residual there is continuous on the compact set of tunings.
Its maximum divided by the value of a given function bounds the
corresponding coefficient in \emph{any} such representation.
In particular, no continuity of the selected coefficients is needed.

Each fixed function is a finite sum of squared moduli of real
polynomials in $z$. Indeed $(1\pm x)/2=|(1\pm z)/2|^2$, and
$x=(z+z^{-1})/2$ on the circle. Monomial shifts clear negative
powers without changing the modulus. Telescope $4^7-P$ one factor
at a time, using
$4-(x-x_j)^2=(2-x+x_j)(2+x-x_j)$.
Each affine factor is a nonnegative combination of $(1\pm x)/2$.
Products and sums preserve the asserted form. Fix the polynomial
representatives once for the entire parameter set. For a polynomial
$F(z)=\sum F_j z^j$ write $F x_t=\sum F_j x_{t+j}$. Replacing
squared moduli by squared norms of these filters, we obtain an
expression with circle symbol $\Psi$,
\[
 Q_t=\kappa\norm{x_{t+21}-x_t}^2+
     \frac{h_0}{2D^2}\norm{x_{t+1}-x_t}^2+
     \sum_\nu a_\nu\norm{F_\nu x_t}^2,\qquad a_\nu\ge0 .
\]
Here we used $(1-z)/\sqrt{2}$ for the first function $1-x$.
All the coefficients $a_\nu$ are uniformly bounded.

\lead{The quadratic window.}
First work on scalar sequences. The expression $r_t-Q_t$ has
zero symbol. Products of two fixed filters reduce by polarization
to squares of fixed filters, or directly to products
$x_{t+i}x_{t+i+k}$ with $k\ge0$. The coefficients of $r_t$ are
bounded as well, by continuity of the multipliers and the bounds
on $D$. For each $k$ the coefficients of $r_t-Q_t$ sum to zero by independence
of the cosines $\cos(k\theta)$. Taking partial sums across $i$
therefore writes each row as a forward difference. In detail, for
coefficients $c_i$ with zero sum, the row of the primitive has
coefficients $-\sum_{j\le i}c_j$. The least index is at least $-26$.
These operations involve only finite sums, differences and bounded
scalar multiples of fixed quadratic forms. Padding their windows
with zeros gives common constants $N$ and $M_{\rm B}$ and, for each
tuning, one real matrix $B$ with
\begin{equation}\label{window}
 \begin{aligned}
 W_t&=\sum_{0\le i,j<N}B_{ij}\ip{x_{t-26+i}}{x_{t-26+j}},
 \qquad |B_{ij}|\le M_{\rm B},\\
 r_t&=Q_t+W_{t+1}-W_t .
 \end{aligned}
\end{equation}
Summing over orthonormal coordinates proves the vector identity
with the very same matrix, in every finite dimension.

Call a matrix \emph{admissible} at a tuning if, for every scalar
stream starting at $t-26$,
\begin{equation}\label{windowbound}
 r_t+W_t-W_{t+1}\ge\kappa |x_{t+21}-x_t|^2 .
\end{equation}
For any such matrix let $Q_t$ denote the left side, also on vector
streams by coordinate addition. The construction proves the
existence of admissible matrices with a common size and bound.
On the strict side we will also use the stronger estimate retaining
the one-step square. The coercivity argument needs only
\eqref{windowbound}.

For a scalar sequence $\pi$ let $L_\ell\pi_t$ denote the sum over
$[t,t+\ell)$ when $\ell>0$, and minus the sum over $[t+\ell,t)$
otherwise. Its forward difference is $\pi_{t+\ell}-\pi_t$. Define
\begin{equation}\label{identity}
 V_t=W_t-\sum_\ell\lambda_\ell L_\ell\pi_t,\qquad
 V_{t+1}-V_t=-Q_t-\sum_\ell\lambda_\ell D_{t,t+\ell}.
\end{equation}
The identity follows from \eqref{gaps}. For fixed tuning, matrix
and objective this defines a continuous function of $Z_t$, with
\begin{equation}\label{lip}
 |V(Z)|\le C\norm{Z}^2 .
\end{equation}
For fixed $N,M_{\rm B}$ the bound is uniform over all matrices satisfying
the size and entry bounds in \eqref{window}, objectives, dimensions
and tunings under consideration. Indeed the samples are bounded by
uniform multiples of the state norm and $0\le\pi\le\ip{u}{v}$
with $\norm{u(x)}\le\norm{x}$. More explicitly, let $L_0\ge1$
bound the Lipschitz constants of both the forward and the inverse
state maps on the parameter range. For $H=N+26$, every sample
used here has norm at most $L_0^H\norm{Z}$. We may take
\[
 C=L_0^{2H}\left(N^2 M_{\rm B}+
 2\sup_{q}\sum_\ell |\ell|\lambda_\ell(q)\right),
\]
where $M_{\rm B}\ge0$ and $q$ ranges over the compact parameter
set of this section. The multipliers are continuous there by
invertibility of the defining system.
Positive constants denoted by $C,c$
may change from line to line.

\subsection{Why the energy is nonnegative}
The argument works directly at equality and on the strict side.
Set $\alpha=(1+b)/G\in(m,1)$ and $\eta=(\alpha-m)/(1-m)$.
Use the path $f_s=(1-s)\alpha\norm{\cdot}^2/2+s f$ for
$s\in[0,1]$, writing $T_s,V_s,D^{(s)}$ for the associated maps,
energies and gaps. Keep the quadratic window fixed as a formula in
the samples. The first three terms in the second line of
\eqref{gaps} are affine in $s$, and the last term is concave. Hence
\[
 D^{(s)}(x,y)\ge (1-s)\eta(1-\eta)\norm{x-y}^2/2 .
\]
For $Z=(x,y)$ and $T_s Z=(y,w)$, strong convexity and \eqref{hb} give
$Gm\norm{y}\le\norm{w-y}+b\norm{y-x}$.
Since $Gm\ge1/100$ and $b<1$, we have
$\max(\norm{x},\norm{y})^2\le20402(\norm{x-y}^2+\norm{y-w}^2)$.
Using lag 1 twice in \eqref{identity} yields
\[
 V_s(Z)-V_s(T_s^2 Z)\ge(1-s)\delta\max(\norm{x},\norm{y})^2,\qquad
 \delta=\lambda_1\eta(1-\eta)/(2\cdot20402)>0 .
\]
Moreover $|V_s(Z)-V_t(Z)|\le L|s-t|\max(\norm{x},\norm{y})^2$.
Indeed $\norm{\nabla f_s(x)-\nabla f_t(x)}\le2|s-t|\norm{x}$
gives the analogous linear bound for each sample by finite forward
and backward substitution. The quadratic terms and the formula for
$\pi$ then give the stated estimate.

Now $T_0^2 Z=-bZ$, so monotonicity and continuity at zero give
$V_0\ge0$. Put $q=(L+1)/(L+1+\delta)$, $s_n=1-q^n$.
If $V_{s_n}$ is everywhere nonnegative, the two-step bound gives
$V_{s_n}(Z)\ge\delta q^n\max(\norm{x},\norm{y})^2$.
Since $L(1-q)\le\delta$, the variation bound gives $V_{s_{n+1}}\ge0$.
Induction and passage to the limit prove $V_1\ge0$.
Already at this point, summing \eqref{identity} and its one-step
shift proves square summability of the 21-step state displacements.
Continuity of $T_f^{21}$ therefore puts every accumulation state
in its fixed point set.

\subsection{Coercivity from the radial derivative}\label{flux}
Evaluate the quadratic identity for $r_t$ on a planar wave
$x_t=\rho^t z^t$, $\rho>0$, without requiring an actual objective.
Put
\begin{align*}
 M_\rho&=(1+b-Gm-b/(\rho z)-\rho z)/D,\qquad
 J_\lambda=\sum_\ell\ell\lambda_\ell,\\
 r(\rho,\theta)&=\sum_\ell\lambda_\ell
 \Re\big[\overline{(1-M_\rho)} M_\rho(\rho^\ell z^\ell-1)\big].
\end{align*}
For every admissible matrix, rotation invariance gives
$W_1-W_0=(\rho^2-1)W_0$. Thus
$Q_0=r(\rho,\theta)-(\rho^2-1)W_0\ge0$ for all $\rho>0$.
If $\Psi(\theta)=0$ this differentiable function vanishes at
$\rho=1$, so its derivative vanishes there. Consequently the circle
symbol of $W_0$ at such a frequency is $\partial_\rho r(1,\theta)/2$.
The directed bounds of Section~\ref{audit} give $J_\lambda>0$ and
\begin{equation}\label{gamma}
 \gamma(\theta)=\tfrac12\partial_\rho r(1,\theta)-
  J_\lambda\Re\big[\overline{(1-M)}M\big]>10^{-3},
 \quad \theta\in\{0,\pm\theta_3,\pm\theta_4,\pm\theta_5\}.
\end{equation}
This test includes the constant mode, which \eqref{circle} cannot
control directly.
For example $\gamma(0)=J_\lambda m/(2(1-m)^2)$ since
$M(0)=-m/(1-m)$ and the derivative of $\rho^\ell-1$ at 1 is $\ell$.
\begin{lem}\label{coercive}
Fix $N$ and $M_{\rm B}$. There exists $c>0$ such that, for every tuning
in $\E$ with $m\ge\tau$, every admissible $N$-by-$N$ matrix
with $|B_{ij}|\le M_{\rm B}$, every finite dimension, every normalized
objective and every state, $V_t\ge c S_t$.
\end{lem}
\begin{proof}
We first prove strict positivity at every nonzero state.
If $V_0=0$, nonnegativity and monotonicity force $V_t=0$ for
$t\ge0$. Equations~\eqref{identity} and~\eqref{windowbound} imply
$Q_t=0$ and $x_{t+21}=x_t$. The entire trajectory is periodic
since $T_f$ is invertible. With Fourier coefficients $\widehat x_k$
normalized by $1/21$, averaging \eqref{window} and using Parseval gives
\[
 0=\operatorname{mean} Q_t=\operatorname{mean} r_t
   =\sum_{k=0}^{20}\Psi(2\pi k/21)\norm{\widehat x_k}^2 .
\]
All present frequencies must be zeros of $\Psi$, hence belong modulo
$2\pi$ to the set in \eqref{gamma}. The mean of
$\sum_\ell\lambda_\ell L_\ell\pi_t$ is $J_\lambda$ times the mean
of $\pi_t$, bounded above by $J_\lambda$ times the mean of
$\ip{u_t}{v_t}$. Applying the symbol formula for $W_t$ at these
zeros yields the contradiction
\[
  0=\operatorname{mean} V_t\ge
  \sum_{k:\,\widehat x_k\ne0}\gamma(2\pi k/21)\norm{\widehat x_k}^2>0 .
\]

\lead{Reduction to a fixed dimension.}
To reproduce $V_0$, retain the entire block $x_{-26},\ldots,x_{N-27}$ in $W_0$ (empty for $N=0$), the first
positions of the 22 forward states at times $0,\ldots,21$, and the
first positions of the 27 backward states at times $0,-1,\ldots,-26$.
Their span together with all the corresponding $u(x)$ has dimension
at most $2(N+49)$. Project orthogonally onto this span and then
embed it isometrically into $\R^{2N+100}$. Denote the composite by
$L$. At each retained position $x$ transport the data $(u,v,\pi)$
to $(Lu,Lv,\pi)$. Since $v=x-u$ belongs to the span,
\eqref{gaps} and the bounds against the origin are unchanged.
Section~\ref{construct} gives a normalized objective in the target
space with gradient $L\nabla f(x)$ and potential $\pi(x)$ at $Lx$.
Starting from $(Lx_0,Lx_1)$, forward and backward substitution
therefore reproduce the transported positions throughout the retained
intervals. In particular the state norm, $W_0$ and all potential
sums agree exactly. The lower bound in this one target dimension
suffices for every finite dimension.

\lead{Compactness including the matrix.}
The parameter set $\E\cap\{\dt\le0\}$ is compact. Adjoin the entries
of $B$ in $[-M_{\rm B},M_{\rm B}]$, imposing \eqref{windowbound} for each
scalar stream. Each test is closed by continuity of the multipliers
and the filter coefficients, so their intersection is compact.
In the target dimension also adjoin unit states and pairs $(f,g)$
with the topology of pointwise convergence of both entries. Require
$f(0)=0$, $g(0)=0$ and, for every $x,y$,
\[
  \tfrac m2\norm{y-x}^2\le f(y)-f(x)-\ip{g(x)}{y-x}
                        \le\tfrac12\norm{y-x}^2 .
\]
These conditions are closed jointly with the parameter $m$ and
imply differentiability with $g=\nabla f$. The argument of
\eqref{gaps} applied to $f$ shows that $g$ is 1-Lipschitz.
In particular $0\le f(x)\le\norm{x}^2/2$ and
$\norm{g(x)}\le\norm{x}$, so the product compactness theorem applies.
The uniform Lipschitz bounds for $g$ and the resulting local bounds
for $f$ give joint continuity of evaluation at moving arguments.
Finite forward and backward substitution is continuous since $b>0$.
Thus $V_0$ is continuous on this compact set and has a strictly
positive lower bound on it, vacuously so if it is empty.
Under $f_s(x)=s^2 f(x/s)$ and $Z\mapsto sZ$, $s>0$, the energy
scales by $s^2$. Rescaling from the unit sphere proves the lemma.
\end{proof}

Combining the construction and the lemma, we can choose
$N,M_{\rm B},c>0$ before the tuning, and one matrix per tuning before
the dimension, objective and initial pair. We obtain
$cS_t\le V_t\le V_0\le C S_0$, proving boundedness in
Theorem~\ref{main}.

\lead{Geometric convergence above the graph.}
When $m>\tau$, choose the window retaining the one-step square.
Set $\delta=h_0/(2D^2)>0$ and $U=V+V\circ T_f$.
Using the same two-step estimate as in the nonnegativity proof gives
\[
 U(T_f Z)+a\norm{Z}^2\le U(Z)\le C_1\norm{Z}^2,\qquad
 a=\delta/20402,\quad C_1=2C .
\]
Indeed the sum of the two successive squared position increments
is at least $\norm{Z}^2/20402$. As $U\ge0$, we have
$a\norm{Z}^2\le U(Z)$ and
$(C_1+a)U(T_f Z)\le C_1 U(Z)$. Iteration gives \eqref{relrate}
with prefactor $\sqrt{C_1/a}$ and ratio $\sqrt{C_1/(C_1+a)}$.
\section{The critical limit set and the dimension bound}\label{low}
At $m=\tau$ let $T$ be the continuous update of a pair. If $Z$ is
any limit point then $T^{21}Z=Z$, since $Z_{t+21}-Z_t\to0$.
In particular a periodic orbit, whatever its initial period,
is fixed by $T^{21}$ at every phase. Indeed its squared 21-step
displacements form a summable periodic sequence.
On such a solution the energy is periodic and nonincreasing.
All terms on the right in \eqref{identity} vanish. The period
average in Lemma~\ref{coercive} therefore restricts the Fourier
support to the constant mode and the six signed contacts.
A constant solution is the minimizer. We next describe all others.

\subsection{Rank of every nonconstant cycle}
Subtract the mean position and translate the objective accordingly.
The filter relations and the gaps \eqref{gaps} are preserved (both
$h$ and its gradient change by translation and affine terms).
The mean gradients of $f$ vanish by summing \eqref{hb}. Thus $x,u,v$
in the translated coordinates all have zero mean. Write
\[
 \omega=e^{2\pi\I/21},\quad \mathcal J_\pm=\{\pm3,\pm4,\pm5\},
 \qquad x_t=\sum_{p\in\mathcal J_\pm} z_p\omega^{pt},
 \qquad z_{-p}=\overline{z_p}.
\]
Use $M_p=M(2\pi p/21)$, $d_k(\ell)=\omega^{k\ell}-1$.
For $\ell=1,9,-4$ equality in \eqref{gaps} gives
\begin{align}
 d_k(\ell)\widehat\pi_k
 &=\sum_{p\le q,\ p+q\equiv k} B_{pq}(\ell) z_p^{\mathrm T} z_q,
 \label{rank}\\
 B_{pq}(\ell)&=(1-M_p)M_q d_q(\ell)
  +\mathbf 1_{p\ne q}(1-M_q)M_p d_p(\ell).\nonumber
\end{align}
The sum uses signed contacts and the complex bilinear product.
For $k=0$ the first two rows force
$((1-x_j)\norm{z_j}^2)_{j\in\J}$ to be proportional to $w$,
because the coefficients are $2\phi_\ell(\theta_j)$. All three modes
are therefore present.

For $k\ne0$ eliminate $\widehat\pi_k$ using row 1. The two new rows
have entries $d_k(1)B_{pq}(\ell)-d_k(\ell)B_{pq}(1)$ for $\ell=9,-4$.
Up to conjugation only $k=1,2,6,7,8,9,10$ occur. For $1,8$ the
two-column determinant has real part of absolute value above $1/50$.
In the other blocks the first entry has the same bound, as verified
in Section~\ref{audit}. Thus all bilinear products except for opposite
indices vanish. In particular $z_j^{\mathrm T}z_j=0$ forces equal
norms and orthogonality of its real and imaginary parts. Distinct
planes are mutually orthogonal. On a centered cycle the lag-1
supports are zero by the kernel calculation. Tightness then makes
$\pi_i$ constant. All position differences belong to the six-plane
spanned by the real and imaginary Fourier columns. Conversely, these
columns are real linear combinations of the positions with coefficients
summing to zero, so the affine dimension is exactly six. The norm
ratios give the shape of Section~\ref{construct} up to translation,
scale and isometric embedding. Projection onto mode 4 distinguishes
the 21 labeled positions, so all return times are multiples of 21
and the least period is 21.

\lead{Uniform geometric convergence through dimension five.}
For a fixed critical tuning and $1\le d\le5$, there is no nonzero
fixed point of $T_f^{21}$. On the compact set of normalized objectives
and unit states used in Lemma~\ref{coercive}, now in dimension $d$,
the squared return displacement therefore has a positive minimum
$\epsilon$. Rescaling gives
$\norm{T_f^{21}Z-Z}^2\ge\epsilon\norm{Z}^2$ for every start.
For $U=V+V\circ T_f$, summing two successive return estimates yields
\[
 U(T_f Z)+\kappa\epsilon\norm{Z}^2\le U(Z)\le 2C\norm{Z}^2 .
\]
The same contraction argument as above proves \eqref{relrate}.
Dimension zero is trivial. Section~\ref{construct} realizes the
nonconstant shape in every $d\ge6$.

\section{Why seven dimensions do not suffice for drift}\label{nodrift}
A nondegenerate connected set of limiting states would supply
arbitrarily close cycles of equal energy. We show that a normalized
difference between them cannot exist in dimensions at most seven.
The last step is a scalar sign obstruction.
\begin{lem}[Scalar obstruction]\label{scalar}
Let $\mathcal H$ be the real space of 21-periodic scalar sequences
supported at $0,\pm3,\pm4,\pm5$. For $y\in\mathcal H$ let $u=My$
denote the filter in Section~\ref{energy}, and $v=y-u$. For parameters
on the critical graph, if
\[
 v_i u_{i+\ell}\ge0\qquad(i\bmod21,\ \ell=0,1,9,-4)
\]
then $y=0$.
\end{lem}
\begin{proof}
We prove this on the larger box
$(G,b)\in\B$, $|m-\mc|\le10^{-5}$. Since the gain of $1-M$
is nonzero on each of the seven modes, a nonzero $y$ gives a
nonzero $v$. Shift time and, if necessary, negate $y$ to achieve
$v_0=\max_i |v_i|>0$. Then $u_0,u_1,u_9,u_{17}\ge0$.

Write $y_i=F_i c$, where the row $F_i$ consists of 1 followed
by the cosine and sine of $i\theta_j$ for $j=3,4,5$ in that order.
Put $J=\norm{c}_\infty>0$, $S=10^{13}$ and round $10^7 F_i$
entrywise to the nearest integer row $W_i$. Form integer rows
\begin{align*}
 H_i&=1615200W_i-615200W_{i-1}-10^6 W_{i+1},\\
 A_i&=2240775W_i-H_i,\qquad B_i=H_i-20980W_i .
\end{align*}
For $E_0=2.2\cdot10^9$ these satisfy
\[
 |A_i c-SD v_i|\le E_0 J,\qquad |B_i c-SD u_i|\le E_0 J .
\]
Indeed $\norm{y}_\infty\le7J$ and $|Gm-0.02098|\le24\cdot10^{-6}$.
The error for $H_i$ divided by $J$ is at most
$7(1615200+615200+10^6)+14S\cdot10^{-6}$.
The added error is at most $7(2240775+S\cdot10^{-6})$ for $A_i$
and $7(20980+24S\cdot10^{-6})$ for $B_i$.

Start with the rows $A_0\pm A_i$ for all $i$, together with
$B_0,B_1,B_9,B_{17},A_0$. Each row $r$ satisfies
$rc\ge-2E_0J$. At a split on an allowed edge $(i,j)$,
adjoin $A_i,B_j$ in one branch and $-A_i,-B_j$ in the other.
The sign hypothesis guarantees the same lower bound in at least
one branch, including when one or both outputs vanish.

The data in Section~\ref{audit} specify 47 splits. At each of
the 48 leaves the target row is $t=-A_0$. At the root we also
use the 14 targets $t=2A_0\pm S e_j^\top$, $0\le j\le6$.
For each target the certificate gives at most seven nonnegative
integer weights on available rows satisfying
\[
 \sum_r n_r\le650\cdot10^8,\qquad
 \Big\|10^8 t-\sum_r n_r r\Big\|_\infty\le10^{16}.
\]
Consequently $tc\ge-(1300E_0+7\cdot10^8)J\ge-0.3SJ$.
Following a valid branch to a leaf gives $A_0c\le0.3SJ$.
The root targets now give $S|c_j|\le2A_0c+0.3SJ\le0.9SJ$
for every $j$, contradicting the definition of $J$.
\end{proof}

\begin{thm}[Finiteness on each positive energy level]\label{minimal}
Fix a tuning on the critical patch, one $f\in\cl_m$ and the energy
$V$ for any admissible matrix from Section~\ref{energy}, with the
six positive multipliers of Lemma~\ref{finite}. If $d\le7$,
then for every $a>0$
\[
 \mathcal P_a=\{Z:T_f^{21}Z=Z,\ V(Z)=a\}
\]
is finite. The states are labeled by their initial ordered pair.
\end{thm}
\begin{proof}
The set is compact by continuity and coercivity. It contains no
equilibrium because the unique equilibrium has energy zero.
Suppose it is infinite. There are distinct states in $\mathcal P_a$
converging to another state in $\mathcal P_a$. Write $(x_i)$ for the
limiting cycle and $(x'_i)$ for the approaching cycles. Their ordered
positions converge by continuity of each finite iterate
with aligned time labels. Divide their differences by
$\epsilon=\max_i\norm{x'_i-x_i}$ and take a subsequential limit,
denoted by a dot. Then $\max_i\norm{\dot x_i}=1$.
The filters give $\dot u,\dot v$. Using \eqref{gaps} in both
directions at the same phase gives
$\dot\pi_i=\ip{v_i}{\dot u_i}$ by squeezing. For a tight edge
$i\to j$ the two cross gaps between the two cycles are nonnegative
and sum to $\ip{v'_i-v_i}{u'_j-u_j}$. Each is $O(\epsilon^2)$.
More explicitly, subtracting the same-phase cross gap from the
cross gap at $i\to j$ gives
$\ip{v_j-v_i}{u'_j-u_j}$ since the unprimed gap is zero.
Dividing by $\epsilon$ gives the equality below. Dividing the sum
of cross gaps by $\epsilon^2$ gives the inequality.
\begin{equation}\label{tangent}
 \ip{v_i-v_j}{\dot u_j}=0,\qquad
 \ip{\dot v_i}{\dot u_j}\ge0,\qquad j-i=0,1,9,-4\pmod{21}.
\end{equation}

Write $x_i=\mu+X_i$ with centered six-plane $E$ and the scale
absorbed in $X_i$. The shape result in Section~\ref{low} implies
\[
 \dot x_i=d_0+\sigma X_i+A X_i+N X_i,\qquad
 A:E\to E,\quad A^{\mathrm T}=-A,\quad N:E\to E^\perp .
\]
Indeed the six real Fourier vectors divided by their known relative
lengths are orthogonal with one common norm. Differentiate their Gram
identity along the normalized differences to obtain this decomposition.
Put $U_i=MX_i$, $V_i=X_i-U_i$. The scale term drops out of the first
equation of \eqref{tangent} because
$\ip{V_i-V_j}{U_j}=0$ on these edges by equal diagonal products
and tightness. Normal terms drop out by orthogonality. Thus
\[
 \ip{V_{j-\ell}-V_j}{M_0 d_0+A U_j}=0,\qquad \ell=1,9,-4 .
\]
The Fourier frequencies of the mean term are $\pm3,\pm4,\pm5$,
disjoint from the sums of distinct signed contacts. At lag 1 the
mean coefficients are nonzero, so $d_0\perp E$. For the skew term
put $C_{pq}(\ell)=(1-M_p)(\omega^{-p\ell}-1)M_q$. The entries for
$z_p^{\mathrm T} A z_q$ at a nonzero sum frequency are
$C_{pq}-C_{qp}$. At zero use $\Im C_{-p,p}$ for $p=3,4,5$ because
the products are purely imaginary. The full ranks checked in
Section~\ref{audit} imply $A=0$.

It remains to rule out scale variation. Write $\overline W(X)$
for the period average of the quadratic $W_t$ on the centered cycle,
and $C_X=\ip{V_i}{U_i}>0$. At frequency zero the symbol of $W_t$
is $J_\lambda M_0(1-M_0)/2$ by Section~\ref{flux}. By orthogonality
of frequencies and of the normal terms,
\begin{align*}
 \dot{\overline W}&=J_\lambda M_0(1-M_0)\ip{\mu}{d_0}
                      +2\sigma\overline W(X),\\
 \dot{\overline\pi}&= M_0(1-M_0)\ip{\mu}{d_0}+\sigma C_X .
\end{align*}
In the second formula use $\dot\pi_i=\ip{v_i}{\dot u_i}$ and zero
mean of each oscillatory term. The average energy is the same for
all these cycles. Hence
$0=\sigma(2\overline W(X)-J_\lambda C_X)$.
By \eqref{gamma}, $\overline W(X)>J_\lambda C_X$ and $J_\lambda>0$,
so $\sigma=0$.

Now all $\dot x_i$ lie in $E^\perp$, of dimension at most one. In
dimension seven their scalar coordinates belong to $\mathcal H$.
The inequality in \eqref{tangent} meets the hypothesis of
Lemma~\ref{scalar},
forcing the variation to vanish. In dimension six the complement
is already zero. This contradicts $\max_i\norm{\dot x_i}=1$.
\end{proof}

\begin{cor}\label{phaseconvergence}
For $d\le7$ every trajectory at the threshold converges phase by phase.
\end{cor}
\begin{proof}
The cluster set of $(Z_{21n})$ is nonempty, compact and connected.
Indeed consecutive differences vanish, so two disjoint compact
pieces with a positive distance could not both be visited infinitely
often without another cluster point outside their small neighborhoods.
Each cluster state is periodic, and has the same energy by continuity
and monotonicity. Write $a$ for the limiting energy. For $a=0$ the
lower bound on $V$ gives convergence to zero. For $a>0$, $\Omega_0$
is contained in the finite set $\mathcal P_a$ by Theorem~\ref{minimal}.
A connected nonempty finite set is a singleton. Boundedness then gives
convergence along phase zero. Continuity of $T_f^i$ gives the remaining
20 limits.
\end{proof}

\subsection{An independent real-coordinate proof of the rank steps}\label{realrank}
Here we give the two rank arguments used in the formal proof.
Write $F_i=(1,\varphi_i)$ as in Lemma~\ref{scalar}, with the six
entries of $\varphi_i$ indexed from zero. Put $U_i^\star=(MF)_i$ and
$V_i^\star=F_i-U_i^\star$, with the time filter applied separately to
each column. A superscript $-$ on such a row deletes the mean entry.
Write $X_i=\sum_{k=0}^5\varphi_{ik}q_k$ and let $H$ be the Gram
matrix of the $q_k$. The potentials $p_i$ below refer to the
translated, centered cycle. Explicitly, $p_i=\pi_i-\ip{\bar v}{u_i}$
up to an additive constant, where $\bar v$ is the original mean of $v$.
For each $j-i=1,9,17$ modulo 21, impose
\[
 V_i^{\star-} H(U_j^{\star-}-U_i^{\star-})^\top+p_i-p_j=0 .
\]
There are 63 rows. Add all 36 symmetry equations, including the
redundant ones. Normalize $p_0=0$. The explicit three-plane cycle
gives a solution with $H$ positive diagonal and all $p_i=0$.
Subtract a multiple of this solution so that $H_{44}=0$.
The resulting $101\times57$ system has trivial kernel, as verified
below. This proves the claimed shape, including the constant
potential on the centered cycle.

For the normalized differences write
$\dot x_i=\sum_{l=0}^6 F_{il}d_l$ and $Y_{kl}=\ip{q_k}{d_l}$.
Along with the first identity in \eqref{tangent}, use
$\ip{\dot v_i}{u_j-u_i}=0$. To see the latter, divide tightness
on the two cycles after subtraction by $\epsilon$. The limit gives
$\dot\pi_j-\dot\pi_i=\ip{\dot v_i}{u_j-u_i}+
\ip{v_i}{\dot u_j-\dot u_i}$. Now use the formula for
$\dot\pi$ and \eqref{tangent}. Consequently
\[
 (V_i^{\star-}-V_j^{\star-})Y(U_j^\star)^\top=0,\qquad
 (U_j^{\star-}-U_i^{\star-})Y(V_i^\star)^\top=0 .
\]
The matrix $[0\mid H]$ satisfies all 126 equations by tightness
and the constant diagonal product. For a nonconstant cycle its
entry $(4,5)$ is positive. Subtract a multiple to set $Y_{45}=0$.
The resulting $127\times42$ system again has trivial kernel.
Thus the only tangential component in the six-plane is radial.
The equal-energy argument above eliminates it.

\lead{Verification of the two kernels.}
Set $d_\ast=SD$, $P_\ast=4\cdot10^{26}$, with $S,A_i,B_i$
from Lemma~\ref{scalar}. Multiply the edge equations by $d_\ast^2$
and use 21 potential variables $r_i=d_\ast^2(p_i-p_0)/P_\ast$.
Their contribution to an edge is $P_\ast(r_i-r_j)$. Keep
$P_\ast r_0=0$ as a separate row. Multiply the symmetry and
matrix normalization equations by $P_\ast$.
Replace $d_\ast V_i^\star,d_\ast U_i^\star$ by $A_i,B_i$ to
form an integer matrix $R_0$. The entrywise error in each filter
row is at most $4\cdot10^8$, by the same rounding argument applied
to one mode. Rounded and true entries are bounded respectively by
$4\cdot10^{13}$ and $5\cdot10^{13}$ in absolute value.
Each varying coefficient is a product of an entry and a difference,
with error below $10^{23}$. Thus for an exact null vector $z$,
$\norm{R_0z}_\infty\le7\cdot10^{24}\norm z_\infty$.

The file \texttt{rank\_data.json} supplies an integer matrix $L$ for
each system. The checker \texttt{check\_real\_ranks.py} verifies that
the sum of absolute values in each row of $L$ is
at most $1.2\cdot10^9$ and each entry of $LR_0-10^{34}I$ has
absolute value at most $10^{31}$. If $n$ is the column count,
\[
 \norm z_\infty\le(0.84+0.001n)\norm z_\infty
                 \le 0.897\norm z_\infty .
\]
This proves both assertions throughout the larger box used in
Lemma~\ref{scalar}, with no decision based on a numerical rank.

\section{Bounded drift at the threshold}\label{drift}
\begin{thm}\label{eight}
At every point on the critical graph over $\B$, there is a single
$f\in\cl_m$ in dimension eight and a trajectory with
$\norm{x_{t+21}-x_t}\to0$ such that the cluster sets of both
$(x_{21n+i})_{n\ge0}$ and $(Z_{21n+i})_{n\ge0}$ are nondegenerate
arcs for every $i$. Its limiting cycles are indexed by a closed interval.
\end{thm}
\begin{proof}
We give the infinite interpolation argument, including pairs with
arbitrarily separated time indices. Write $X_{ij},U_{ij},V_{ij}$
for the projections onto plane $j$ of the threshold data $X_i,a_i,v_i$
from Section~\ref{construct}. In this section choose squared radii
$\phi_9\times\phi_1$ with each row evaluated at the three contacts.
These equal the previous squared radii multiplied by the same
positive constant $\prod_j(1-x_j)/D^4$.
In complex notation the three vectors on plane $j$ are
$X_{ij}$, $M_j X_{ij}$ and $(1-M_j)X_{ij}$, respectively.
Put
\[
 R_{ij}=(b X_{i-1,j}-X_{i+1,j})/D,\quad
 C_j=\ip{V_{ij}}{U_{ij}},\quad A_j=\ip{X_{ij}}{R_{ij}},\]
\[
 L_{j\ell}=\ip{V_{ij}}{U_{i+\ell,j}},\quad C_0=\sum_j C_j .
\]
These scalars are independent of $i$. Define
\[
 s_\ell(y)=\sum_j
 \ip{V_{ij}-yR_{ij}}{U_{ij}-U_{i+\ell,j}
                   +y(R_{ij}-R_{i+\ell,j})}.
\]
By \eqref{support}, $s_\ell(0)=C_0-\sum_jL_{j\ell}$ vanishes precisely
on residues $0,1,9,-4$. Section~\ref{audit} verifies
\begin{equation}\label{driftchecks}
 C_j>|A_j|,\quad L_{5\ell}>0\quad(\ell=0,1,9,-4),\qquad
 s_\ell'(0)<0\quad(\ell=1,9,-4).
\end{equation}
Here $R_{ij}$ is the derivative of $M_\rho X_{ij}$ at $\rho=1$.
For $s_\ell'(0)$ the lagged phases and weights are fixed.
The derivative here acts only on the multipliers of the two
factors in the support test.

For $\delta=1/10$ set
\[
 a(t)=1+t^{-1/2},\qquad \alpha(t)=\delta\sin(\log t),\]
\[
 c_3(t)=c_4(t)=a(t),\qquad
 c_5(t)=a(t)(\cos\alpha(t),\sin\alpha(t)).
\]
At integer times $t$ sufficiently large take $i=t\bmod21$ and
\[
 x_t=\bigoplus_j X_{ij}\otimes c_j(t).
\]
The first two components use two real coordinates each and the last
uses four. Denote the same sums with $U,V$ in place of $X$ by
$\bar u_t,\bar v_t$. The recurrence prescribes $u_t=\bar u_t+e_t$,
$v_t=\bar v_t-e_t$, with components
\[
 e_{tj}=\frac{b X_{i-1,j}\otimes(c_j(t)-c_j(t-1))
          -X_{i+1,j}\otimes(c_j(t+1)-c_j(t))}{D}
       = R_{ij}\otimes c'_j(t)+O(t^{-2}).
\]
This uses $c'_j=O(t^{-1})$, $c''_j=O(t^{-2})$. Crucially choose
\[
 p_t=\tfrac12 C_0 a(t)^2+\ip{\bar v_t}{e_t}-\tfrac12\norm{e_t}^2 .
\]
For $s$ of phase $i+\ell$ put $d_j=c_j(s)-c_j(t)$,
$d^2=\sum_j\norm{d_j}^2$. Expanding gives the exact gap
\begin{align}
 p_s-p_t+\ip{v_t}{u_t-u_s}
 &=s_\ell(0)a(t)a(s)+\tfrac12 C_0(a(t)-a(s))^2 \nonumber\\
 &\quad+L_{5\ell}a(t)a(s)(1-\cos(\alpha(s)-\alpha(t)))\nonumber\\
 &\quad+\ip{\bar u_s-\bar u_t}{e_t}
       +\ip{\bar v_s-\bar v_t}{e_s}
       -\tfrac12\norm{e_s-e_t}^2 .\label{driftgap}
\end{align}

Suppose there are nonpositive gaps with $s\ne t$ and
$n=\min(s,t)\to\infty$. Pass to fixed phases. On the 17 inactive
residues the first term dominates the angular term. In the common
scaling of Section~\ref{audit}, $s_\ell(0)>0.00014$ on these residues
and $|L_{5\ell}|<0.005$, while $1-\cos(\alpha(s)-\alpha(t))\le0.02$.
The last line tends to zero. On the
four remaining residues the first two lines are at least $c d^2$ by
\eqref{driftchecks}. In each inner product in the last line separate
the phase change at a common amplitude vector from the change $d_j$.
Since $\ip{c_j(t)}{c'_j(t)}=a(t)a'(t)$, the last line is
$O(n^{-3/2}+d/n)$. If $\max(s,t)/n$ stays away from one along a
subsequence then $d\ge c n^{-1/2}$ from the radial coordinate, and
the error is $o(d^2)$. Hence $s/t\to1$.

For $\ell=1,9,-4$ the two phase-change coefficients sum to
\[
 \sum_j\left(
 \ip{U_{i+\ell,j}-U_{ij}}{R_{ij}}+
 \ip{V_{i+\ell,j}-V_{ij}}{R_{i+\ell,j}}\right)=s_\ell'(0).
\]
Here $\ip{V_{ij}}{R_{ij}}=\ip{V_{i+\ell,j}}{R_{i+\ell,j}}$
by invariance under the planar rotation.
The last line of \eqref{driftgap} is therefore
$-s_\ell'(0)/(2t^{3/2})+o(t^{-3/2})+O(d/t+t^{-2})$.
The first term is positive, and an error bounded by $K d/t$ is
absorbed by $c d^2/2+O(t^{-2})$. This rules out these three residues.

Finally let $\ell=0\bmod21$ and $k=s-t$, so $|k|\ge21$, $k=o(t)$.
Here the first two lines are exactly $\sum_j C_j\norm{d_j}^2/2$.
The radial coordinate gives $\norm{d_j}\ge c |k|t^{-3/2}$ for every
$j$, including at turning points of the angle. Taylor's formula at
either endpoint yields
\[
 e_{tj},e_{sj}
 =R_{ij}\otimes(d_j/k)+O(|k|/t^2)=R_{ij}\otimes(d_j/k)+o(\norm{d_j}).
\]
Thus the whole gap is
$\sum_j(C_j/2+A_j/k)\norm{d_j}^2+o(d^2)>0$.
This final contradiction proves strict positivity for all distinct
pairs on a common infinite tail.

Both $p_t$ and $\ip{u_t}{v_t}-p_t$ tend to
$C_0/2>0$. Increase the starting index $N$
if necessary. The finite-valued convex function
\[
 P(y)=\sup\left(\{0\}\cup
 \{p_t+\ip{v_t}{y-u_t}:t\ge N\}\right)
\]
has $P(0)=0$, $P(u_t)=p_t$, $v_t\in\partial P(u_t)$ by the gaps and
bounded data. The conjugate construction of Section~\ref{construct}
realizes all these gradients simultaneously. Choose $N$ divisible by
21 and start with the pair at $N,N+1$. In each residue class,
rounding $\exp(2\pi n+\xi)$ to the nearest integer in that class
realizes any limiting log angle $\xi$ modulo $2\pi$. Adjacent angles
differ by $o(1)$ and $a(t)\to1$. Thus the limit pairs are exactly the
frozen embeddings indexed by the interval $[-\delta,\delta]$,
and $\norm{x_{t+21}-x_t}\to0$.

At a fixed phase $i$, the last block of just one limiting position is
$X_{i5}\otimes(\cos\alpha,\sin\alpha)$. Contracting the first factor
against $X_{i5}/\norm{X_{i5}}^2$ recovers the direction and hence
$\alpha$, since $2\delta<2\pi$. This gives continuous injections of
the interval into the position and pair spaces, homeomorphisms onto
their images by compactness. The fixed fourth mode distinguishes
different phase labels. By continuity of the recurrence a frozen
pair advances through its 21 labels at the same angle.
\end{proof}
Together with Corollary~\ref{phaseconvergence} and the energy estimates
this proves Theorem~\ref{main}.

\section{Prescribing the limit dynamics}\label{frame}
\subsection{A construction using paired coordinates}\label{prescribe}
\begin{cor}\label{continuum}
For every $p\ge1$ and every nonempty compact connected set
$K\subset\R^p$, there is an objective at the threshold in dimension
$6+2p$ such that the cluster set of $(Z_{21n})$ is homeomorphic to
$K$. Even on the critical graph, its topology is therefore not
restricted to a smooth curve.
\end{cor}
\begin{proof}
The assertion also follows from Theorem~\ref{realize} by zero padding,
since for $d=6+2p$ the available dimension is
$\lfloor 3p/2\rfloor\ge p$. We give an independent construction.
Translate and rescale $K$ into the ball of radius $1/25$.
There is a $C^2$ curve $q:[0,\infty)\to\R^p$ inside that ball,
with bounded first two derivatives and cluster set $K$. Indeed
connectedness gives finite chains in $K$ at any positive mesh
(the chain components are relatively open and closed). At stage $n$
visit a finite $1/n$-net by such chains of mesh $1/n$, starting
at the previous endpoint. Allow at least one step per stage.
Join consecutive points in one unit of time along the segment
with a fixed smooth increasing parametrization having zero first
and second derivatives at both ends. The distance to $K$ tends to
zero and every point of $K$ is approached.

Use Theorem~\ref{eight} with the direction of $c_5(t)$ replaced by
\[
 \xi(\log t),\qquad \xi(s)=\big(\sqrt{1-\norm{q(s)}^2},q(s)\big)
                    \in\R^{p+1}.
\]
The direction has unit norm and $1-\ip{\xi(s)}{\xi(t)}\le0.02$
for all $s,t$. In \eqref{driftgap} replace the cosine by this inner
product at log times. The derivative bounds, radial lower bounds and
all gap estimates are unchanged. The logarithmic grid for any fixed
residue has mesh tending to zero, so bounded speed gives exactly the
same cluster directions as continuous log time. The limiting pairs
depend continuously and injectively on the direction, since the fifth
mode is nonzero. Compactness proves the claimed homeomorphism.
The construction uses $4+2(p+1)$ coordinates.
\end{proof}

\subsection{More parameters from a moving plane}
\begin{proof}[Proof of Theorem~\ref{realize}]
Put $q=d-6$, $p=\lfloor3q/4\rfloor$. A choice of starting time
divisible by 21 aligns the phase labels with those of the trajectory.
We replace the last plane by an orthonormal two-frame
$F(y)$ in $\R^{q+2}$ depending on $y$ in a small ball of $\R^p$.
Two properties are needed. First, for every direction $h$,
$F^{\mathrm T}dF[h]=0$. Second, the matrix
$P_h=dF[h]^{\mathrm T}dF[h]$ at zero must satisfy
\begin{equation}\label{aniso}
 \frac{\lambda_{\max}(P_h)-\lambda_{\min}(P_h)}
 {\operatorname{tr} P_h}\le 1/\sqrt{2}\qquad (h\ne0),
\end{equation}
with $P_h$ a positive scalar multiple of the identity for at least
one nonzero direction. The first condition removes the linear
change of an active support. Directions in a narrow cone about the
special direction permit motion with small distortion of the plane.

\lead{An explicit frame.}
Put $k=q-p$ and write $q=4n+r$ with $0\le r<4$. Split the $p$
coordinates of $y$ into $n$ triples and, only if $r>0$, one additional
block of size $r-1$. A block of size zero still contributes a row.
There are $k$ blocks in all. Assign each a quadratic $H_j$ and a
linear form $l_j$ as follows.
\begin{center}
\begin{tabular}{lcc}
\hline
Variables & $H_j$ & $l_j$\\
\hline
$a,b,c$ & $-ab$ & $2a+c$\\
$a,b$ & $-ab$ & $2a$\\
$b$ & $0$ & $b$\\
none & $0$ & $0$\\
\hline
\end{tabular}
\end{center}
Let $H=\sum_j H_j$, $l=(l_j)_j$. In $\R^{p+2}$ set
$U=(y,\sqrt{1-\norm{y}^2-H^2},H)$ and let $N$ be the smooth unit
normal of this graph within the sphere, equal to the last coordinate
vector at zero. In $\R^{p+2}\oplus\R^k$ take
\[
 F=\left[(U,0),\ \frac{(N,l)}{\sqrt{1+\norm{l}^2}}\right].
\]
Orthogonality to both $U$ and its tangent space gives
$F^{\mathrm T}dF=0$. At zero the two derivative columns have
nontrivial entries $h$ and $(-\nabla^2 H\,h,l(h))$ respectively,
padding the first with zeros. Thus the Gram matrices add over blocks.

For a triple $(a,b,c)$ the ratio in \eqref{aniso} is
$2|a|\sqrt{b^2+(a+c)^2}/(2a^2+b^2+(a+c)^2)\le1/\sqrt2$.
For a pair this same formula applies with $c=0$, since the deleted
coordinates are zero in both derivative columns. For a singleton the
ratio is zero. The estimate is preserved under addition by the triangle
inequality on the traceless part. Along a $b$-axis of any nonempty
block the Gram matrix is the identity for a unit direction.

\lead{Static supports for two frames.}
For each tight lag including zero, the old fifth-plane vectors
$v=V_{i5}$ and $u=U_{i+\ell,5}$ satisfy
\[
 \ip{v}{u}>\norm{v}\norm{u}/\sqrt2
\]
by the normalized test in \texttt{verify\_drift.py}.
Consequently $v^{\mathrm T} P_h u\ge c\norm{h}^2$ at zero by
splitting $P_h$ into its scalar and traceless parts. This persists
near zero by compactness of unit directions. Differentiating
$F^{\mathrm T}dF=0$ along a line gives
$F^{\mathrm T}d^2F[h,h]=-P_h$. Taylor's formula thus gives uniformly
\[
 v^{\mathrm T}\big(I-F(y)^{\mathrm T} F(y')\big)u
 \ge c'\norm{y-y'}^2
\]
on a sufficiently small ball. The inactive supports retain strict
slack by continuity.

\lead{A trajectory exploring the prescribed set.}
Choose $\epsilon_0=1/2$. Fix a $b$-axis of a nonempty block.
Use its unit vector $e_b$ and the vectors $e_b+e_i/10$ for all other
coordinate axes. These form a basis. At zero the ratio in
\eqref{aniso} is below $1/5$ on this basis. Indeed for a perturbation
in the same block only the $a$-direction can give a nonzero ratio.
Its square is $4r^2(1+r^2)/(1+3r^2)^2<1/25$ at $r=1/10$.
A different block adds a positive semidefinite matrix of trace at
most $6r^2$ to the identity. Shrink the ball so that the ratio stays
below $\epsilon_0$ on these finitely many lines throughout the ball,
using $P_h$ now for the derivative Gram matrix at the current point.
Choose a closed ball about zero small enough that all these ratios
are uniformly below $1/2$ and that, for any two parameters in the
ball, the angular loss at each inactive lag is at most
$10^{-4}a(t)a(s)$. The latter condition follows by continuity at
the constant frame and finiteness of the inactive residues. Fix this
ball before choosing the path and rescale the prescribed set into
a smaller concentric ball.
Repeat the chain construction of Corollary~\ref{continuum}, now
splitting each short displacement into successive moves along the
chosen basis directions. At mesh $\epsilon$ all intervening points
stay within $C\epsilon$ of the initial point of that displacement,
since the basis is fixed. Start at sufficiently small mesh. Use a
unit of time per move with the same smooth endpoints. This gives
a bounded $C^2$ path $y(s)$ with bounded derivatives. Its velocity
is always zero or parallel to a chosen direction. Its cluster set
is precisely the prescribed set after rescaling.

Keep the first two planes as before. In the last plane replace the
map $X\mapsto X\otimes c_5(t)$ by
$X\mapsto Y(t)X$ where $Y(t)=a(t)F(y(\log t))$. Thus
$Y^{\mathrm T}Y'=aa'I$, $Y'=O(t^{-1})$ and $Y''=O(t^{-2})$.
Use the same potential $p_t$ as in Theorem~\ref{eight}.
In \eqref{driftgap} replace the angular term by
\[
 a(t)a(s)v^{\mathrm T}
 \big(I-F(y(\log t))^{\mathrm T}F(y(\log s))\big)u .
\]
The first lines on the tight residues control the square of
$|a(s)-a(t)|+\norm{y(\log s)-y(\log t)}$.
The new error in plane 5 is $Y'(t)R_{i5}+O(t^{-2})$. The identity
for $Y^{\mathrm T}Y'$ gives exactly the same radial terms. Bounded
derivatives of $F$ control the remaining differences by the new
distance. This proves the estimates for separated times and for
distinct phases as in Theorem~\ref{eight}.

For equal phases, $s-t=k'\ne0$, $k'=o(t)$, put $B=Y(s)-Y(t)$
and $P=B^{\mathrm T}B$. With $F_t=F(y(\log t))$ we have
\[
 \norm{B}_{\rm F}^2=2(a(s)-a(t))^2+
 a(t)a(s)\norm{F_s-F_t}_{\rm F}^2\ge c(k')^2 t^{-3}.
\]
In particular the norm controls the parameter difference, since the
first frame column includes $y$. At both endpoints Taylor's formula
gives $Y'=B/k'+O(|k'|/t^2)=B/k'+o(\norm{B}_{\rm F})$.
Pass to a subsequence. If $|k'|\to\infty$ both errors $e_{t5},e_{s5}$
are $o(\norm{B}_{\rm F})$. Thus the last line of \eqref{driftgap}
from this plane is $o(\norm{B}_{\rm F}^2)$, and the positive static
bound controls the full gap together with the other two planes.
Here the bounded derivatives of $F$ also bound $\norm{B}_{\rm F}$
from above by a constant times the parameter and radial differences.

It remains to consider fixed $k'\ne0$. Only in this case do we use
$B=k'Y'(t)+o(\norm{B}_{\rm F})$. The contribution of
plane 5 to the gap is, up to $o(\operatorname{tr} P)$,
\[
 \tfrac12 V_{i5}^{\mathrm T} P U_{i5}
        +(k')^{-1}X_{i5}^{\mathrm T}P R_{i5}.
\]
Indeed the first term follows by symmetrizing the two equal-phase
diagonal terms, with the skew part of $F(y)^{\mathrm T}F(y')$
of order $O(\norm{y-y'}^3)$ by the Taylor identity above.
The second follows from the difference quotient for $Y$.
Now $Y'^{\mathrm T}Y'$ is the sum of $a'^2 I$ and
$(a/t)^2 P_{y'(\log t)}$ evaluated at the current parameter.
Consequently the eigenvalue difference of $P$ divided by its trace
is bounded by $\epsilon_0+o(1)$. Writing $P$ as a scalar matrix
plus its traceless part, the contribution divided by
$\operatorname{tr}P/2$ is at least
\[
 C_5/2+A_5/k'-(\epsilon_0+o(1))
 \left(\norm{V_{i5}}\norm{U_{i5}}/2+
 \norm{X_{i5}}\norm{R_{i5}}/21\right).
\]
For clarity, write $r_5^2=\norm{X_{i5}}^2$. Directed arithmetic gives
\[
 \frac{C_5}{r_5^2}>0.193,\quad
 \frac{|A_5|}{r_5^2}<0.013,\quad
 \frac{\norm{V_{i5}}\norm{U_{i5}}}{r_5^2}<0.26,\quad
 \frac{\norm{X_{i5}}\norm{R_{i5}}}{r_5^2}<0.726 .
\]
Hence before the vanishing error the bound per unit squared radius is
strictly greater than
\[
 \frac{0.193}{2}-\frac{0.013}{21}
 -\frac12\left(\frac{0.26}{2}+\frac{0.726}{21}\right)
 =\frac{571}{42000}.
\]
This is why the path was required to move along selected lines.
The estimate \eqref{aniso} for unrestricted directions suffices for
static gaps but gives no such positive bound by this calculation.
The other planes retain the same-phase estimate of Theorem~\ref{eight}.
The interpolation argument therefore gives a single objective.

\lead{Uniformity over all time pairs.}
Here is a direct way to choose a common tail in the preceding
argument. Put $n=\min(s,t)$ and fix a small $\eta>0$.
For $|s-t|\ge\eta n$ the radial difference is at least
$(1-(1+\eta)^{-1/2})/\sqrt n$. For $|s-t|<\eta n$ and distinct
active phases, the two radial terms change by $O(\eta n^{-3/2})$
when their leading coefficients are both evaluated at $n$. Choose
$\eta$ so that this error is less than $0.0065\,n^{-3/2}/4$.
For equal phases in this range let $d$ be the Euclidean norm of the
three changes in amplitude maps, using the Frobenius norm for a frame.
Taylor's bound $O(|k'|n^{-2})$ is $O(n^{-1/2}d)$ by the radial lower
bound. Replace the two endpoint errors in plane 5 by $BR_{i5}/k'$
and do the same in the fixed planes. For large $|k'|$ the resulting
correction is bounded by $C d^2/|k'|$, which the static bound absorbs
above a fixed cutoff. Below it only finitely many nonzero lags remain,
so the fixed-lag argument is uniform. On the ball fixed above the
inactive lags retain a static margin of at least $1/25000$. After
fixing the chart and the path, we may therefore choose one starting
time, divisible by 21, for all ordered pairs in the tail.

\lead{All phases and their update.}
Let $\mathcal X_i(u)$ denote the position obtained by freezing the frame
at the rescaled parameter $u\in K$ and setting the radial factor to
one. Write $H_i(u)=(\mathcal X_i(u),\mathcal X_{i+1}(u))$, taking indices modulo 21.
Successive parameter changes tend to zero. Since
$\log(t+21)-\log t\to0$, each residue has vanishing mesh in
logarithmic time. Bounded speed and approximation by the nearest
such time give every point of $K$ at each phase. Conversely, from
any convergent phase subsequence one can extract a further subsequence
with a limiting parameter, necessarily in the rescaled set. Thus
$\Omega_i=H_i(K)$ and the corresponding position cluster set is
$\mathcal X_i(K)$. Continuity gives $T_fH_i(u)=H_{i+1}(u)$.

\lead{Recovery from one position.}
The fourth harmonic has nonzero amplitude in a fixed plane and
order 21, so it distinguishes different phase labels even when
the parameters differ. For a fixed phase $i$ put $w=X_{i5}\ne0$.
The static estimate for two frames also holds with $v=u=w$,
since $\ip{w}{w}>\norm{w}^2/\sqrt2$. Shrinking the chart in advance
for these finitely many extra tests, we obtain
\[
 \tfrac12\norm{F(y)w-F(y')w}^2
    =w^{\mathrm T}\big(I-F(y)^{\mathrm T}F(y')\big)w
    \ge c\norm{y-y'}^2 .
\]
Thus the last block of a single labeled position determines its
parameter. Both $(u,i)\mapsto \mathcal X_i(u)$ and $\Phi(u,i)=H_i(u)$
are continuous injections of a compact space, hence homeomorphisms
onto their images. The second image is $\Omega$. The update law
implies least period 21, and when $K$ has more than one point
each position phase has more than one limit point.
\end{proof}

\subsection{Dimension of families at a fixed energy}
\begin{prop}[Dimension of smooth families]\label{families}
Fix a tuning on the critical patch in dimension $d\ge6$, one
objective and one energy associated to an admissible matrix as in
Theorem~\ref{minimal}. Let
$u\mapsto(x_0(u),\ldots,x_{20}(u))$ be a $C^2$ immersion of a
nonempty $C^2$ manifold into $(\R^d)^{21}$ whose values are labeled
nonconstant 21-cycles on a common energy level. Then the manifold
has dimension at most $\max(0,d-7)$.
\end{prop}
\begin{proof}
It suffices to use one chart of the source and one point $u$ where
its derivative is injective. Write $X=(X_0,\ldots,X_{20})$ in that
chart and $L_i=DX_i(u)$. For any direction $v$, the velocity
$DX(u)v$ satisfies the tangent relations of
Theorem~\ref{minimal}. Indeed these follow by taking the two
cross-cycle inequalities for $X(u+tv)$ and $X(u)$, using tightness
within each cycle, and passing to the limit in the difference
quotients. The Fourier support condition passes to the limit as
well. Up to the scalar exclusion, the tangent argument applies in
every dimension. Thus all $L_i$ take values in $F=E^\perp$, where
$E$ is the six-dimensional oscillatory span at $u$. Moreover,
if all $L_i v$ lie on one line, projecting onto a unit vector on
that line and using Lemma~\ref{scalar} gives $L_i v=0$ for every
$i$. Injectivity then gives $v=0$.

For nearby $y$, the same normality statement with the span at $y$
gives
\[
 \ip{X_i(y)-X_j(y)}{DX_j(y)w}=0 .
\]
Differentiate in the original ambient space at $u$ in direction
$v$, then subtract the identity with $v$ and $w$ interchanged.
The second derivatives cancel by symmetry, as do the terms
involving two copies of $L_j$. We obtain
\[
   \ip{A v}{B w}=\ip{A w}{B v}
   \qquad (A,B\in\mathcal P:=\operatorname{span}\{L_0,\ldots,L_{20}\}).
\]

Choose $A\in\mathcal P$ of maximal rank. This is the regular
element argument for flat bilinear forms \cite[Lemma 11]{DJ}.
We give a version that avoids differentiating a basis of a kernel.
For $x\in\ker A$ and $B\in\mathcal P$, the identity gives
$Bx\perp R:=\operatorname{im} A$. Fix a linear section $g$ of
$A$ over $R$. If $Bx\ne0$, the map
\[
 R\times\R\longrightarrow F,\qquad
 (v,s)\longmapsto v+tBgv+sBx
\]
is injective at $t=0$ and hence for all sufficiently small $t$.
For $t\ne0$ its value is $(A+tB)(gv+(s/t)x)$, contradicting
maximality. Thus $Bx=0$ for every $B\in\mathcal P$. The common
kernel is zero, so $A$ is injective.

This bounds the source dimension by $q=\dim F=d-6$. If equality
holds and $q>0$, the operators $L_i A^{-1}$ on $F$ are
self-adjoint by the identity for $A,L_i$, and commute by the
identity for $L_i,L_j$. A common eigenvector $z\ne0$ exists.
Indeed, on a common nonzero invariant subspace of minimum dimension,
each operator has a nonzero eigenspace, which is itself invariant
under all the operators and therefore is the entire subspace.
Taking $v=A^{-1}z$ contradicts the line exclusion above.
\end{proof}

The upper bound can be compared with a concrete smooth family. Fix
$d\ge8$, put $p=\lfloor3(d-6)/4\rfloor$, and use the closed unit ball
of $\R^p$ in the construction of Theorem~\ref{realize}. Write $c>0$
for the chart scale. On a neighborhood of zero all the frozen positions
are $C^2$. To recover the parameter $w$, take the zeroth position,
undo the fixed ambient isometry and project onto the first $p$ coordinates
in the moving block. At phase zero the mode-5 direction is $(1,0)$, so
this projection gives $r_5 c w$, where $r_5>0$ is the mode-5 radius.
Differentiation shows that the derivative of the family is injective
throughout a neighborhood of zero.

Every frozen pair belongs to the limit set of the same realizing
trajectory. The continuous energy $V$ is nonincreasing along
the trajectory and hence is constant on this limit set. The common
level is positive because every frozen pair has least period 21.
This gives a $p$-dimensional immersed family on one positive level,
attaining the upper bound for $d=8,9,10$.
This bound concerns immersed families and leaves open the maximal
topological dimension of a general compact connected phase cluster set.
\section{What smoothness changes}\label{smooth}
Proposition 3.5 and the discussion following it in \cite{PV2}
exclude a uniform rate over a class of objectives at the threshold.
Here we ask what happens for a \emph{single} smooth objective when
the initial state varies.
\begin{thm}\label{smoothth}
Fix a tuning on the critical graph. For every $f\in\cl_m$ the
gradient fails to be Fr\'echet differentiable at every phase of
every nonconstant periodic orbit. If $\nabla f$ is Fr\'echet
differentiable everywhere, there exists $0<r<1$ such that for each
initial pair there exists $C(Z_0)>0$ with
$\norm{Z_n}\le C(Z_0)r^n$ for all $n\ge0$. This includes every
$C^2$ objective in the class. Nevertheless, for this same tuning
in dimension six there exists a single real analytic $f\in\cl_m$
with minimizer zero for which no $C>0$ and $0<r<1$ give
$\norm{Z_n}\le C r^n\norm{Z_0}$ for every $Z_0$ and every $n\ge0$.
\end{thm}
\begin{proof}
Write $D(a,b)$ for the directed gap \eqref{gaps} at two positions.
When $D(a,b)=0$, insertion of any $y$ gives
\[
 0\le D(a,y)+D(y,b)
   =\ip{v(y)-v(a)}{u(y)-u(b)}.
\]
Suppose that consecutive positions $a,b,c$ on a nonconstant cycle
have $D(a,b)=D(b,c)=0$. Put $w=u(c)-u(b)$ and $y(t)=b+tw$.
For $0\le t\le1$ apply the displayed inequality to $(b,b)$ and
$(b,c)$ with $y=y(t)$. Weight the results by $1-t$ and $t$ and add.
This gives $0\le-\norm{v(y(t))-v(b)}^2$. Hence $v(y(t))=v(b)$
and $u(y(t))=u(b)+tw$. If $\nabla f$ is differentiable at $b$ then
\[
 t\longmapsto \ip{v(y(t))-v(a)}{u(y(t))-u(b)}
\]
is differentiable at zero and has a minimum there by the incoming
edge inequality. Its right derivative $\ip{v(b)-v(a)}{w}$ must
vanish. Expanding the gaps shows that this derivative equals
$D(a,c)-D(a,b)-D(b,c)=D(a,c)$, contradicting the strict lag-two gap.
Indeed every periodic state is fixed by $T_f^{21}$, its nonconstant modes have the centered
orthogonal shape of Section~\ref{low}, and its lag-one gaps vanish.
The centered potential is constant by equality at lag one, so
\eqref{support} gives $D(a,c)>0$. The argument applies at every phase.

If the gradient is differentiable everywhere, zero is therefore the
only possible accumulation state. Compactness of the orbit closure
gives $Z_n\to0$. Let $H=D(\nabla f)(0)$. Symmetry of the second
Fr\'echet derivative at a point gives $H=H^\top$, and the two
gradient bounds imply $mI\preceq H\preceq I$. Set $p=1+b$,
$A=pI-GH$ and $J(x,y)=(y,Ay-bx)$. As $0<Gm\le G<2p$ in \eqref{schur},
$-pI\prec A\prec pI$. The quadratic form
\[
 Q(x,y)=p(\norm{x}^2+\norm{y}^2)-2\ip{x}{Ay}
\]
is positive definite, as is seen in the variables $x+y,x-y$.
For $z=Ay-bx$, direct expansion gives
\[
 Q(x,y)-Q(y,z)=(1-b)\norm{z-x}^2.
\]
Equality on two successive steps would imply $Ay=px$ and $Ax=py$,
hence $Q(x,y)=0$. Thus $U=Q+Q\circ J$ satisfies $U(JZ)<U(Z)$
for $Z\ne0$. Since $T_f(Z)=JZ+o(\norm{Z})$, compactness of the
unit sphere and homogeneity give $U(T_f Z)\le r^2 U(Z)$ near zero
for some $0<r<1$. Indeed, a sequence violating every such local
bound would, after normalization and extraction, give a unit vector
$Y$ with $U(JY)\ge U(Y)$. Quadratic norm equivalence, iteration after entry and absorption of
the finite initial segment give $\norm{Z_n}\le C(Z_0)r^n$.

\lead{A fixed analytic example.}
Let $f_0$ be the six-dimensional objective in
Section~\ref{construct} realizing every nonnegative integer dilation of a
nonzero 21-periodic state $Z_*$. Let $K$ be the standard Gaussian
density on $\R^6$. Define
\[
 H(x)=\int K(y)f_0(x-y)\,dy,\qquad
 f(x)=H(x)-H(0)-\ip{\nabla H(0)}{x}.
\]
A change of variable gives
\[
 H(x+h)=e^{-\norm h^2/2}
          \int K(y)f_0(x-y)e^{-\ip{y}{h}}\,dy .
\]
For $\norm h\le R$ the absolute sum of the exponential series in
the integrand is bounded by $e^{R\norm y}$. Since $f_0$ has at most
quadratic growth, the resulting Gaussian majorant is integrable.
Termwise integration gives a convergent power series about each $x$.
Averaging the two quadratic support bounds gives the same bounds for $H$
with gradient $\int K(y)\nabla f_0(x-y)\,dy$. The affine correction
preserves them and gives $f(0)=0$, $\nabla f(0)=0$. Thus $f\in\cl_m$
is real analytic and
\[
 \sup_x\norm{\nabla f(x)-\nabla f_0(x)}
    \le \int K(y)\norm{y}\,dy+\norm{\nabla H(0)}<\infty .
\]

The two updates differ by a uniformly bounded amount, and $T_{f_0}$
is Lipschitz. Induction gives a finite $M_n$ with
$\norm{T_f^n Z-T_{f_0}^n Z}\le M_n$ for all starts at each fixed
time $n$. If a common relative bound held, choose a multiple $n$
of 21 with $Cr^n<1$. Since $T_{f_0}^n(kZ_*)=kZ_*$ for every
positive integer $k$, it would follow that
\[
 (1-Cr^n)k\norm{Z_*}\le M_n
\]
for arbitrarily large $k$, a contradiction.
\end{proof}
\section*{Scope and open questions}
The construction uses three active frequencies. We do not infer
drift thresholds for other spectra. The geometric estimates above
the graph and through dimension five on the graph are relative to
the initial state. On the lower side we proved existence of cycles
in every $d\ge6$. This does not classify all lower-dimensional
trajectories throughout that side. On the graph the largest
dimension of a smooth immersed family at one level remains open
when $\lfloor3(d-6)/4\rfloor<d-7$. The embedding hypothesis in
Theorem~\ref{realize} is sufficient. Determining which compact
connected sets can occur at a given dimension without smooth
parameterizations is a separate problem.

\section*{Computational methods and disclosure}
A separate Lean 4.28.0 development verifies normalized versions of
Theorems~\ref{main} and~\ref{realize} on the critical graph.
The formal proof fixes the origin at the minimizer with value zero
and records both quadratic support bounds in Section~\ref{flux}.
It uses the maximum norm on state pairs. This and the Euclidean
product norm differ by at most a factor of $\sqrt2$.
Within the namespace \texttt{HB.Phase}, the principal statements are
\begin{center}
\begin{tabular}{ll}
\hline
Declaration & Conclusion on the critical graph\\
\hline
\texttt{Patch.unique\_critical} & Unique critical root in the specified interval\\
\texttt{Patch.bounded\_returns} & Boundedness, square summability and contact support\\
\texttt{Patch.finite\_levels} & One energy with finite positive periodic levels in $d\le7$\\
\texttt{Patch.seven} & Convergence of all phases in $d\le7$\\
\texttt{prescribed} & The cyclic product in Theorem~\ref{realize}\\
\texttt{drift\_iff} & Existence of drift exactly for $d\ge8$\\
\hline
\end{tabular}
\end{center}
The construction takes a continuous injection of a compact connected
metric space into the stated coordinate space. It produces the
objective and initial state. The proof uses the real systems of
Section~\ref{realrank} and the finite branching argument of
Lemma~\ref{scalar}. No rank, spectral, storage or interpolation
certificate is assumed in these final declarations. The axiom
reports use only propositional extensionality, classical choice
and quotient soundness. The accompanying Python programs provide
independent arithmetic checks and are separate from the Lean build.

\lead{Matching the quantifiers.}
For a differentiable $\mu$-strongly convex objective with
$L$-Lipschitz gradient, let $x_*$ be its minimizer. The reference
theorem {\small\texttt{Normalize.normalize}} proves existence and
uniqueness of $x_*$, both support bounds for
$[f(x_*+\cdot)-f(x_*)]/L$, and the gradient formula. It conjugates
every iterate by translation of both positions, with step size
$G=\alpha L$. Thus the normalization introduces no extra hypothesis
on the original objective.
The two equivalent state norms preserve convergence, square
summability and the phase cluster sets. In the comparison, the
cluster predicate uses the neighborhood definition of a cluster
point, equivalent in metric spaces to the subsequence definition.

\lead{Additional declarations.}
In the namespace {\small\texttt{HB.\allowbreak{}Phase.\allowbreak{}Patch}}, {\small\texttt{partials}} and
{\small\texttt{analytic\_\allowbreak{}tau\_\allowbreak{}extension}} cover the derivative bounds and
the local extension, including at boundary points.
The full-box checks are in {\small\texttt{Outside.finite\_certificate}}.
The six coefficients normalized at lag one and their common height
are unique by {\small\texttt{Outside.contacts\_unique}}.
The result {\small\texttt{Uniform.regular\_weights}} covers
continuity on the closed box. For every fixed window length and
entry bound, {\small\texttt{Uniform.uniform\_upper}} proves the
existence of the uniform constant in \eqref{lip} even before
imposing the scalar stream inequality. The displayed choice of
constant above is one direct estimate.

The theorem {\small\texttt{Uniform.window\_existence}} supplies a
common window size and entry bound on and above the graph. A
matrix may depend on the tuning. For \emph{every} admissible matrix
within any specified size and bound,
{\small\texttt{Uniform.all\_windows}} and
{\small\texttt{Uniform.critical\_windows}} give the corresponding
universal conclusions. The extra one-step decrease strictly above
the graph is in {\small\texttt{Outside.strict\_energy}}.

Below the graph, {\small\texttt{below\_\allowbreak{}cycle}} constructs a nonconstant cycle.
On the graph, {\small\texttt{critical\_\allowbreak{}cycle\_\allowbreak{}iff}} gives the dimension threshold
for such cycles and {\small\texttt{exact\_\allowbreak{}period}} identifies all return times.
Through dimension five, {\small\texttt{critical\_\allowbreak{}five\_\allowbreak{}geometric}} gives a
common geometric estimate at each tuning.
The reference proofs for every admissible matrix pass through the
weight bounds, the equal-height identity, a degree-50 Bernstein
certificate and the scalar stream inequality lifted to the ambient
space. For the critical graph see
{\small\texttt{all\_certified\_levels}} and
{\small\texttt{all\_certified\_immersions}}. The theorem
{\small\texttt{lower\_immersions}} gives a single family for
every qualifying energy, allowing its level to depend on the energy.
These are derivative bounds for charts. They impose no general
bound on the topological dimension of a realized set.

In {\small\texttt{HB.Phase}}, the declaration
{\small\texttt{Harmonic.Cert.fifth\_strict}} gives all four strict
bounds for the fifth mode at unit radius. The declaration
{\small\texttt{interval\_eight\_joint}} puts the position and state
arcs and the vanishing 21-step displacement on the same trajectory.
For a prescribed embedding into $\mathbb R^p$, $p\ge1$,
{\small\texttt{paired\_dimensions}} specializes the realization to
dimension $6+2p$.

\lead{Comparison with explicit statements.}
The Lean 4.28.0 audit covers 152 project modules and 1,045 public
theorem and lemma declarations. A separate Lean 4.37.1 port selects
twelve statements in the namespace \texttt{Phase21}.
\begin{itemize}
\renewcommand{\labelitemi}{\(\bullet\)}
\item \texttt{unique\_critical} isolates the root in the stated
interval. The three rows in \texttt{Critical} expand \eqref{poly}
for lags $1,9,-4$, in that order. In particular the two factors of
the last row use $(1-T_4)/(1-x)=8x^2(1+x)$ and $-U_3=4x-8x^3$.
\item \texttt{all\_orbits} gives the universal claims of
Theorem~\ref{main}, including a common periodic solution for the
21 limiting phases when $d\le7$.
\item \texttt{drift\_iff} asserts the existence of an objective
and an initial pair with drift if and only if $d\ge8$.
\item \texttt{prescribed} gives the cyclic product,
the phase sets and the least periods in Theorem~\ref{realize}.
The arc in Theorem~\ref{main} follows by taking $d=8$ and $K=[0,1]$,
since the embedding dimension is then one. A singleton $K$ gives
a cycle as the limit set and does not produce drift.
\item \texttt{prescribed\_positions} adds injectivity of the
position map and identifies each projected phase cluster set for
the same objective and trajectory.
\item \texttt{immersion\_families} checks the upper bound of
Proposition~\ref{families} for one continuous coercive energy
per objective satisfying the stated decrease inequality. Its
statement does not prescribe a matrix representation for that
energy. The universal matrix statement is checked separately in
\texttt{all\_windows}. A local chart with injective derivative at
one point suffices.
\item \texttt{cycle\_singular} proves failure of differentiability
of the gradient at both positions of every nonzero returning state.
\item \texttt{geometric\_of\_gradient} fixes one geometric factor
for a given objective, with a prefactor depending on the start.
\item \texttt{analytic\_no\_global\_rate} gives one analytic
six-dimensional example excluding a uniform relative estimate.
\item \texttt{above\_geometric} fixes both constants before the
objective and start for each tuning strictly above the graph and
each fixed dimension.
\item \texttt{all\_windows} specifies the six multipliers, their
uniqueness, the scalar stream test and the energy formula. It
includes existence of admissible matrices, uniform upper and lower
estimates, and the critical level and immersion bounds for every
such matrix. The upper estimate requires only the size and entry
bounds on the matrix.
\item \texttt{lower\_immersions} fixes one objective and one
$\lfloor3(d-6)/4\rfloor$-parameter family before the continuous
energy satisfying the coercivity and decay assumptions. The
positive level may depend on that energy.
\end{itemize}
The independent comparison is restricted to these twelve targets.

The reference run passed the nine arithmetic checks and the Lean build, including the axiom audit.
The question and solution modules were elaborated separately.
The diagnostic compared the ten definitions, including their bodies, and all
selected theorem types. Lake Comparator checked the exported
statements and allowed axioms under Linux \texttt{bubblewrap}
isolation. The default Lean kernel and both external kernels,
con-ron and NanoDa, accepted the solution export.
The only theorem holes are in \texttt{Challenge.lean}, which specifies
the questions. The proofs do not import this module.
The table identifies private GitHub Actions runs. These runs do not
constitute registration with Palomar.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\hline
Lean & Git commit & Actions run\\
\hline
4.28.0 & \texttt{01ccbf51fe90aed48dd2e96cfd79586689a117f3} & \texttt{52220885171}\\
4.37.1 & \texttt{8ec40ecbefbc99ee98bebef7a17b485353a4a2a2} & \texttt{52220475254}\\
\hline
\end{tabular}
\end{center}

\paragraph{Research process and use of AI.}
Yaozhi Tang directed the project, selected which extensions to pursue
and requested the study of the seven-to-eight dimensional transition,
the realization of prescribed limit sets, formal proofs and repeated
verification. AI agents working through OpenAI Codex developed the
mathematical arguments, searched for and checked certificates,
wrote the Lean proofs and Python programs, investigated the literature
and drafted and revised the manuscript. Further AI sessions tested
the arguments and produced simulated referee reports. The author has not independently
verified the mathematical arguments. No external human peer review is
claimed.

\paragraph{Reproducibility.}
After unpacking the verification supplement, change to the
\texttt{reference/} directory. For the main results, start with
\texttt{Research/Phase.lean}. The entry point \texttt{Research.lean}
imports the full project, including the window bounds and corollaries.
The audit program is \texttt{certificates/audit\_phase.py}.
The correspondence between
the mathematical definitions and the formal statements remains
open to inspection, as do the arguments outside the formalization.
The nine arithmetic checks in Appendix~\ref{audit} can be run
independently of Lean.

\lead{Verification supplement.}
The archive {\small\texttt{02-phase-drift-verification.zip}} contains
the two source trees listed above, under \texttt{reference/} and
\texttt{comparison/}, respectively. A separate rational calculation
checks the three expanded Chebyshev rows, the moving-frame identities
and selected numerical margins.
This additional check in \texttt{audit/} is separate from the Lean proofs and the two recorded runs.
The SHA-256 digest of the archive is
\begin{center}
\small\ttfamily
1c9f07f920ac7f4aae90d04af0ed7615\\
929a269caa84035cdc9e824696ad1363
\end{center}

\appendix
\section{Reproducing the finite checks}\label{audit}
The nine programs under \texttt{reference/checks/} use only the Python
3.10 or later standard library. Run each from that directory, for
example \texttt{python -B verify\_phase.py}. Numerical comparisons use
integers and rationals. Printed decimals are for inspection.
\lead{Algebraic nodes.}
Set $u=2\cos(2\pi/21)$. Then
\[
 P(u)=u^6-u^5-6u^4+6u^3+8u^2-8u+1=0.
\]
Indeed $z^6P(z+z^{-1})(1+z+z^2)=1+z^7+z^{14}$.
The polynomial is strictly increasing on $[1.9,2]$ by expansion
about $1.9$, and $1.9<u<2$ by the elementary cosine bound.
Alternatively, reduction modulo $P$ gives $z^{21}+z^{-21}=2$ on
the unit circle. The root isolated in this interval gives an argument
in $(0,\pi/6)$ and hence the unique positive multiple $2\pi/21$ there.
The programs use rational root brackets, recurrences and integer
square roots for the complex phases.

\lead{Polynomial and flux tests.}
\texttt{verify\_phase.py} uses outward rounding on a grid of
$10^{-82}$, with integer Chebyshev coefficients and interval
differentiation of the three-row determinant. A midpoint left
preconditioner is applied to the linear system for the correction
to a trial solution of \eqref{polyid}. All interval pivots must avoid
zero. Divide each polynomial basis element successively by
$x-x_j$ twice per node, retaining the quotient. Linearity makes their
combination the exact quotient, since the total remainder vanishes
by the interpolation equations. For $R(t+a)=\sum_i c_i t^i$,
$a=-1,0$, test the 21 Bernstein coefficients on each unit interval,
\[
 b_j=\sum_{i=0}^j c_i\binom ji/\binom{20}i,\qquad 0\le j\le20 .
\]
All exceed $0.3$, since the computed lower bound exceeds $0.34$.
As a second test, write $t=(1+x)/2$. Elevate to degree 50
on the full interval by replacing each $x^k$ by
$(t-(1-t))^k(t+(1-t))^{50-k}$. Divide the coefficient of
$t^j(1-t)^{50-j}$ by $\binom{50}{j}$. Applying this linear map to
each basis quotient before combining the intervals gives a minimum
lower bound above $0.34$ on all 51 coefficients.
The script also checks the minimum multiplier exceeds $0.00004$,
the mass is below $1.2$, and \eqref{gamma} by differentiating $M_\rho$.
All parameter inequalities are established on continuous boxes.

\lead{An independent off-graph check.}
Group the six lags into residue classes. Let $c_j$ be the column
with entries $P_1(x_j),P_9(x_j),P_{-4}(x_j)$, and put
$v=(c_4-c_5)\times(c_3-c_5)$. Then $v_3=W$ and
$v\cdot c_j=-\dt$. These identities fix the sign of the height
before solving for the individual multipliers. In the angular
identity for $D^2\Psi$ the derivative at $\theta_j$ is
$h_0\sin\theta_j$, a term which vanishes on the graph. The separate
formal calculation encloses the multiplier ratios on eight subboxes
obtained by bisecting each coordinate. Subtracting the exact common
height gives three double roots in \eqref{polyid}. After elevation
to degree 50 on $[-1,1]$, all 51 normalized Bernstein coefficients
of the quotient are at least $301/1000$. This suffices for the
54-function decomposition in Section~\ref{energy}.
\lead{Fourier and drift tests.}
\texttt{verify\_rank.py} and the four scripts importing its rational
operations use a wider vertical range $|m-\mc|\le10^{-5}$ over $\B$.
The former checks \eqref{rank}, including the zero-frequency kernel.
For \eqref{driftchecks}, \texttt{verify\_drift.py} uses the complex
multipliers $M_j$, $1-M_j$ and
$(b\omega^{-j}-\omega^j)/D$ for $U,V,R$. With the scaling specified
in Section~\ref{drift}, the three support derivatives are below
$-0.0065$. All 17 inactive supports exceed $0.00014$.
For the four tight residues it checks twice the squared positive
fifth-plane inner product exceeds the product of the squared norms.
\texttt{verify\_tangent.py} checks the skew and mean equations from
\eqref{tangent}. At sum 1 it uses rows 1 and 9, and at sums 2, 7, 8,
9 it uses row 1. The absolute real parts of these minors exceed
$0.349$ and $0.035$, respectively. At zero the three-column real
determinant exceeds $0.0465$.

\lead{Integer certificates for Lemma~\ref{scalar}.}
The file \texttt{cone\_data.json} contains a binary tree
and sparse lists of row indices and integer weights.
The checker \texttt{verify\_cones.py} first encloses the true samples
strictly inside their rounding cells. It orders the initial rows
as all differences, all sums, the four $B$ rows and finally $A_0$.
Indices start at zero. It verifies the edge of every split, visits
every leaf exactly once and recomputes the two integer bounds for
all 62 targets. The largest mass divided by $10^8$ is $644.63780746$,
and the largest residual is $44\,815\,500\,000\,000$.
Finding the weights used linear programming. Checking them requires
only the inequalities in the proof.

\lead{An independent reduction by extreme rays.}
Here is a second check of Lemma~\ref{scalar}.
Both filters have nonzero gains on these modes. For nonzero $y$,
both outputs are nonzero. Their means are multiples of the mean of
$y$ by $M_0=-m/(1-m)$ and $1-M_0$, respectively. Negate $y$ if
needed so that the mean of $v$ is nonnegative and that of $u$ is
nonpositive.

Intersect $\mathcal H$ with each output's closed coordinate orthant,
keeping its zero coordinates fixed at zero. Each resulting cone is
pointed, and its section by unit one-norm is a compact polytope
(the norm is linear there). Decomposing into extreme rays, choose
one ray per output with the required weak mean sign. A nonzero ray
coordinate has the true sign at that coordinate. Every extreme ray
is determined up to orientation by six independent zero coordinates,
since the space has dimension seven. Thus the list obtained from all
six-row kernels and both orientations is exhaustive.

For each pair of rays retain only pairs compatible with the displayed
products. Opposite nonzero signs on two neighbors of a common vertex
force the actual output at that vertex to vanish. Apply this test
in both directions of the bipartite incidence relation
$i\mapsto i+\{0,1,9,-4\}$. The enumeration below
checks that in every surviving case the forced zero equations
on $y$ have rank seven. Thus this route gives the same contradiction.

\lead{Scalar sign enumeration.}
The mode order is $(-5,-4,-3,0,3,4,5)$ in
\texttt{verify\_scalar.py}. Append a variable seventh evaluation row to
the six selected zero rows. The determinant is purely imaginary
since conjugation reverses seven columns. Its imaginary part as a
function of the seventh index spans the real null line if the six
rows are independent. Otherwise it vanishes identically. The mean
is the imaginary part of the cofactor of the constant column.
Determinants are expanded modulo $z^{21}-1$. Rational enclosures
decide nonzero imaginary signs. To certify exact zeros, the algorithm
reduces $\sin(j\theta)/\sin\theta$ by the recurrence with multiplier
$u$ modulo $P$, for $\theta=2\pi/21$.

A simultaneous cyclic shift preserves all conditions. Taking one
representative per cyclic gap pattern of the six zeros and both
allowed orientations gives 2547 distinct $v$ sign patterns modulo
shifts. Reversing signs and restoring all shifts gives 53445 patterns
for $u$. The eight compatible pairs force the following zero rows.
The entries in the last column are lower bounds rounded down on the
absolute pivots when eliminating the seven real Fourier coordinates
from the rows of $Dv$ and $Du$.
\begin{center}
\small
\begin{tabular}{llr}
\hline
Zeros of $v$ & Zeros of $u$ & Minimum pivot\\
\hline
12,14,16,18 & 2,4,6,8 & 0.1146\\
5,16,18,20 & 2,4,10,12 & 1.1247\\
5,16,18,20 & 2,8,10,12 & 1.1375\\
3,5,16,18 & 2,8,10,12 & 1.4384\\
4,8,10,12,18,20 & 2,7,15,17 & 0.8216\\
4,10,12,18,20 & 2,7,15,17 & 0.6258\\
2,8,10,18 & 0,5,7,13,15 & 0.6140\\
2,8,10,18 & 0,5,7,13,15,17 & 0.5846\\
\hline
\end{tabular}
\end{center}

\lead{Independent enumeration.}
The program \texttt{recheck\_scalar.py} imports none
of the other verification modules. It examines all 54,264 six-row
sets and all 116,280 seven-row sets before reducing by rotation.
There are 21 dependent six-row sets and 882 independent six-row sets
giving zero mean. The sign test retains eight of the 136,124,415
ordered pairs in the reduced lists. For each surviving pair, select
seven forced rows. For the matrix $A_0$ of rational center
approximations and the total perturbation $E$, including rounding,
the program verifies
\[
 \norm{A_0^{-1}}_\infty<21,\qquad
 \max_{ij}|E_{ij}|<3\cdot10^{-5},\qquad
 \norm{A_0^{-1} E}_\infty<0.00441.
\]
Thus the selected minor stays invertible throughout the test box.
This verifies the ranks by a different calculation from the pivot
bounds in the table.

\lead{Moving-frame constants.}
The final program \texttt{check\_margins.py} uses the rational phase
bounds of \texttt{verify\_rank.py}. It verifies the four normalized
cosines exceed $0.72$, the constants used with $\epsilon_0=1/2$ and
the initial bound on the chosen basis. Its additional test with
$k'=-21$ concerns a relaxation to all Gram matrices with the static
anisotropy bound. That relaxation permits a negative estimate. The
path constructed in Section~\ref{frame} has the stronger directional
bound used in the fixed-$k'$ argument.


\begin{thebibliography}{99}
\raggedright
\bibitem{Polyak} B. T. Polyak.
\emph{Some methods of speeding up the convergence of iteration methods}.
USSR Computational Mathematics and Mathematical Physics 4 (1964), 1--17.
\bibitem{GTD} B. Goujaud, A. Taylor and A. Dieuleveut.
\emph{Provable non-accelerations of the heavy-ball method}.
\arx{2307.11291}.
\bibitem{PV} D. Pasechnyuk-Vilensky and M. Tak\'a\v{c}.
\emph{Two Answers on Heavy-Ball Dynamics}. 2026.
\arx{2610.09912v2}.
\bibitem{PV2} D. Pasechnyuk-Vilensky and M. Tak\'a\v{c}.
\emph{Optimal supports in infinite zero-sum games and the convergence threshold of the heavy-ball method}. 2026.
\href{https://hexagonmath.org/2612.02915v1}{Hexagon 2612.02915v1}.
\bibitem{RZ} F. Ren and S. Zheng.
\emph{Dimension Rigidity of Polyak Heavy-Ball Cycling: Sharp 3D/4D and 5D/6D Separations}.
2026. \href{https://doi.org/10.5281/zenodo.25223188}{doi:10.5281/zenodo.25223188}.
\href{https://github.com/nut109/heavy-ball-cycling-dimension-rigidity/blob/3b1d39aa04af14843d7cf48ae7ab2df7d5751bc9/paper/main.tex\#L112}{Versioned source, Theorem 1.2}.
\bibitem{Ma} P. Ma.
\emph{A Cantor Family of Critical Heavy-Ball Tunings: Spectral Rigidity
and the Quintic Dimension Law}. Lean verification archive v3.2.1, 2026.
\href{https://github.com/peiyuan0320-sys/cantor-critical-heavy-ball-lean/blob/c25259bc40cc0eb295cdc421a1d69713153b5358/README.md}{Versioned description and scope}.
\bibitem{Fokin} M. V. Fokin.
\emph{On limit sets of trajectories of dynamical systems of gradient type}.
Mathematics of the USSR-Sbornik 44 (1983), 447--458.
\href{https://doi.org/10.1070/SM1983v044n04ABEH000977}{doi:10.1070/SM1983v044n04ABEH000977}.
\bibitem{MN} H. Marzougui and I. Naghmouchi.
\emph{On totally periodic $\omega$-limit sets}.
Houston Journal of Mathematics 43 (2017), no.~4, 1291--1303.
\arx{1406.4401v2}.
\bibitem{AR} E. Akin and J. Rautio.
\emph{Chain transitive homeomorphisms on a space: all or none}.
Pacific Journal of Mathematics 291 (2017), no.~1, 1--49.
\href{https://doi.org/10.2140/pjm.2017.291.1}{doi:10.2140/pjm.2017.291.1}.
\bibitem{THG} A. B. Taylor, J. M. Hendrickx and F. Glineur.
\emph{Smooth Strongly Convex Interpolation and Exact Worst-case Performance of First-order Methods}.
Mathematical Programming, 2017.
\href{https://doi.org/10.1007/s10107-016-1009-3}{doi:10.1007/s10107-016-1009-3}.
\bibitem{AM} D. Azagra and C. Mudarra.
\emph{An extension theorem for convex functions of class $C^{1,1}$
on Hilbert spaces}. \arx{1603.00241}.
\bibitem{DJ} M. Dajczer and M. I. Jimenez.
\emph{Genuine infinitesimal bendings of submanifolds}. \arx{1904.10409}.
\end{thebibliography}
\end{document}